\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{booktabs,tikz}
\definecolor{ink}{HTML}{075D65}
\definecolor{rust}{HTML}{A84819}
\usepackage[colorlinks,allcolors=ink,pdftitle={A fifth colour needs at least nine directions}]{hyperref}
\hypersetup{pdfauthor={Fabien Stepho},
  pdfsubject={Unit distance graphs, abelian Cayley graphs and chromatic number},
  pdfkeywords={unit distance graph, abelian Cayley graph, chromatic number, Lean 4}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\chimax}{\chi_{\max}}
\newcommand{\dotp}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\rank}{rank}
\begin{document}
{\centering
  {\LARGE A fifth colour needs at least nine directions\par}
  \vspace{5pt}
  {\large Fabien Stepho}\enspace\textperiodcentered\enspace
  Independent researcher, France\par
  {\small\href{https://orcid.org/0009-0006-6271-2275}{ORCID 0009-0006-6271-2275}
    \enspace\textperiodcentered\enspace
    \href{mailto:stepho.fabien.research@gmail.com}{stepho.fabien.research@gmail.com}\par
    1 January 2027
    \enspace\textperiodcentered\enspace
    \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}}
\begin{abstract}
Choose finitely many unit vectors in the plane and join two points whenever their
difference is one of them, up to sign. How many directions are needed to force a fifth
colour? We show that four colours are enough for any eight directions, so that
$\chimax(7)=\chimax(8)=4$ in the notation of Eng, Harris, Krebs, Meeks and Schmidt. They are also
enough for any number of directions that satisfy at most five independent integer relations. Hence a
fifth colour needs at least nine directions and at least six independent relations, while known graphs
show that $36$ directions can force it. If nine directions are enough, their rational rank is three.
We also give infinitely many sets of seven directions that need four colours and contain no triangle.
The first of them gives a triangle-free drawing with $17$ points and $33$ edges. A supplement gives another
proof of the theorem of Cr-Chromium-24 that three colours are enough for six directions.
The main results are verified in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

Draw a graph in the plane with all its edges of length one, and count the
directions of its edges, parallel edges counting once. A triangle uses three
directions and needs three colours. The Moser spindle uses seven and needs four. How many
directions does a graph need before it can require a fifth colour?

Let $S$ be a finite set of unit vectors, no two of them equal or opposite. We
call its elements \emph{directions} or \emph{steps}. Identify the plane with
$\C$, let $G=\langle S\rangle$ be the additive group generated by $S$, and let
$\Gamma(S)$ be the graph on $G$ in which $x$ and $x+s$ are joined for every
$x\in G$ and $s\in S$. Up to translation, every connected finite graph drawn with
unit edges in these directions is a subgraph of $\Gamma(S)$. Following Eng, Harris, Krebs,
Meeks and Schmidt~\cite{EHKMS}, let $\chimax(n)$ be the largest chromatic number
of $\Gamma(S)$ over all sets $S$ of at most $n$ directions. They proved that
$\chimax(1)=\chimax(2)=2$ and $\chimax(3)=\chimax(4)=3$
\cite[Corollary~1.1]{EHKMS}, noted that the spindle gives $\chimax(7)\ge4$, and
left the values for $n\ge5$ open.

For four colours the relations between the steps matter more than their number. Let the
\emph{rank} $r$ of $S$ be the dimension of its rational span, so that the steps
satisfy $|S|-r$ independent integer relations.

\begin{theorem}\label{thm:main-four}
If $|S|\le\max(8,r+5)$, then four colours are enough for $\Gamma(S)$.
\end{theorem}

For instance, a hundred directions of rank $95$ never need a fifth colour.

\begin{corollary}\label{cor:five}
\begin{enumerate}
\item $\chimax(7)=\chimax(8)=4$.
\item If $\Gamma(S)$ needs a fifth colour, then $S$ has at least nine directions, and they
satisfy at least six independent integer relations. If it has exactly nine, its rank is three.
\end{enumerate}
\end{corollary}

\begin{proof}
The spindle has seven directions and needs four colours, so (1) follows from
Theorem~\ref{thm:main-four}. If five colours are needed, the same theorem gives $|S|\ge9$ and
$|S|\ge r+6$. When $|S|=9$ this means that $r\le3$. In rank one or two three colours are enough
(Proposition~\ref{prop:plane}), so $r=3$.
\end{proof}

\paragraph{The gap.}
Known graphs show that $36$ directions can force a fifth colour. Parts's graph with $509$
vertices~\cite{Pa} needs five colours, and Davidson~\cite[Appendix~B]{Da} found that its edges have
$36$ directions, counted without orientation. We find the same number for the graph of Heule with
$529$ vertices~\cite{He}. Its directions have rank $8$. Hence the least number of directions that can
force a fifth colour is between $9$ and $36$, and the least number of independent relations is between
$6$ and $28$.

\paragraph{What is counted.}
The set $S$ is chosen first, and the colouring may depend on it. Two points are joined in
$\Gamma(S)$ only if their difference is in $\pm S$. To apply these results to the graph formed
by \emph{all} the pairs at distance one in a finite set of points, one must therefore count the
directions of all these pairs.

\paragraph{Fewer directions.}
The values $\chimax(5)=\chimax(6)=3$ complete the list. They are due to others, after numerical
evidence reported by Gal\'an~\cite{Ga}. Alexander
Tolmachev~\cite{To}, in a note dated 25~December 2026, and the author of the repository
\emph{astra-math-notes}, who writes under the name
Cr-Chromium-24~\cite{Cr5}, separately posted proofs of
$\chimax(5)=3$ on 26~December. Both show more generally that three colours are enough for any number of
directions that satisfy at most two independent relations. On
29~December Cr-Chromium-24~\cite{Cr6} posted a proof of $\chimax(6)=3$, so that seven is the
least number of directions that can force a fourth colour. We learned of these notes after
writing our own proof for six directions. It follows another route, uses neither a flatness
theorem in dimension three nor a large computer search, and is verified in Lean. We give it in
a separate supplement~\cite{Su}. The present article does not depend on it.

\paragraph{Seven directions.}
Section~\ref{sec:seven} gives infinitely many sets of seven directions that need four colours
and contain no triangle. Most of them have rank four, like the spindle, but infinitely many have
rank three, the least possible rank. Triangle-free graphs of rank three that need four colours were
already known~\cite{Pu}.

\paragraph{The whole plane.}
The question is a finite version of the Hadwiger--Nelson problem, which asks for the
chromatic number $\chi(\R^2)$ of the graph joining all pairs of points at distance
one. By the de Bruijn--Erd\H os theorem~\cite{BE}, $\chimax(n)=\chi(\R^2)$ for all
sufficiently large $n$, as noted in~\cite{EHKMS}. De~Grey's finite graph~\cite{dG} shows that
$\chimax(n)\ge5$ for some $n$, and a proof that $\chi(\R^2)=7$ was announced on
31~December 2026~\cite{OAI}. We do not use these results.

\paragraph{Method.}
A \emph{character} is an additive map $\theta:\C\to\Q/\Z$. If it sends every step
into the arc $[\frac14,\frac34]$, then cutting the circle into four equal half-open arcs
gives a proper $4$-colouring of $\Gamma(S)$. Two characters also give a $4$-colouring if,
at every step, one of the two is equal to $\frac12$. This happens when the steps split into two
linearly independent families. By a theorem of Edmonds, such a splitting exists unless too many
steps lie in a subspace of small rank. A further step can be added to such a colouring, layer by layer, if it is not in the group
generated by the other steps. With these two facts the proof comes down to at most eight directions of
rank three and nine directions of rank four.

In these two cases we look at the classes of the steps modulo $2G$. Adding a half-turn to a
character moves the steps of some classes by $\frac12$, and one of the two positions always lies in
$[\frac14,\frac34]$. The difficulty comes from the steps in $2G$, which do not move. The geometry is used in two ways. A
relation between unit vectors obeys a strict triangle inequality, and if a two-dimensional rational
subspace contains three steps, then all its scalar products are rational. In rank four, the last
configuration has three such subspaces with a common step, and it is excluded because the resulting square roots are independent over~$\Q$.

\paragraph{Earlier work.}
Lupini~\cite[Corollary~1.2]{Lu} and Gal\'an~\cite[Theorem~W]{Ga} show that a Cayley graph
of an abelian group is $3$-colourable if and only if some additive map from the group to $\R/\Z$
sends its generators into $[\frac13,\frac23]$. For finitely many generators the values can
be taken in $\Q/\Z$. We only need the easy direction, which is older. The splitting of the steps
into two independent families comes from the proof of a theorem of Alon, Buci\'c and
Sauermann on typical norms \cite[Theorem~6.1]{ABS}. To satisfy two relations at once we use
a theorem of Malikiosis, Santos and Schymura on lattice zonotopes \cite[Theorem~D]{MSS}. Cr-Chromium-24 also
shows, from a recent theorem of Wang and Xue~\cite{WX}, that five colours are enough when there are at most
three independent relations~\cite{CrF}. Theorem~\ref{thm:main-four} gives four colours in this case. The total change of colour along a closed walk, which
we follow around pentagons in Section~\ref{sec:seven}, is three times the winding number of Krebs
and Sankar \cite[Definition~3.5 and Proposition~3.6]{KS}. One of our sets of seven directions
already occurs in a graph of Exoo and Ismailescu~\cite{EI}, as explained in
Section~\ref{sec:seven}. For the seven directions of the spindle, the chromatic number four is
due to Alm and Manske~\cite[Theorem~1]{AM}.

\paragraph{Plan.}
Section~\ref{sec:seven} treats seven directions. Section~\ref{sec:tools}
collects the tools, and Section~\ref{sec:eight} describes the colourings with two bits.
Section~\ref{sec:rankthree} treats eight directions of rank three. Section~\ref{sec:five} proves
Theorem~\ref{thm:main-four}. Section~\ref{sec:end} describes the Lean
verification and lists two questions.

\section{Seven directions that need four colours}\label{sec:seven}

Take $\beta=i/3$, which is the case $n=3$ below. Three moves by $\beta$ make one step of length one, so the points
where they start and end must have different colours. We write $\beta$ as a sum of
two unit vectors and add a few directions so that, in every $3$-colouring, moving by
$\beta$ always changes the colour by the same amount modulo~$3$. Three such moves
then leave the colour unchanged, and three colours fail.

Fix an integer $n\ge3$ and put
\[
\alpha=\frac{\sqrt{n^2-1}}n,\qquad \beta=\frac in .
\]
Then $\alpha+\beta$ and $\alpha-\beta$ have length one. Let $U_n$ be the set of the
seven vectors
\begin{equation}\label{eq:family}
\begin{aligned}
u_1,u_3&=\frac\alpha2\pm\frac{\sqrt{3n^2+1}}{2n}\,i,&
u_5&=\alpha+\beta,&u_7&=n\beta=i,\\
u_2,u_4&=\frac\beta2\pm\frac{\sqrt{4n^2-1}}{2n},&
u_6&=\alpha-\beta .&&
\end{aligned}
\end{equation}
In particular $u_1+u_3=\alpha$ and $u_2+u_4=\beta$.

For $n=3$ these directions occur in a triangle-free graph on $19$ vertices found by
Exoo and Ismailescu~\cite{EI}. Up to an isometry, they are the directions of the pairs
at distance one among fourteen of its vertices, whose coordinates are listed in
\cite[Table~3]{SF}. The whole graph uses other directions as well.

\begin{theorem}\label{thm:seven}
Let $n\ge3$ be a multiple of~$3$. Then $U_n$ is a set of seven directions,
$\Gamma(U_n)$ contains no triangle, and its chromatic number is four. For
different values of $n$ these sets are not congruent.
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,
  v/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=5pt},
  e/.style={->,draw=ink,line width=1pt,shorten <=3.5pt,shorten >=3.5pt},
  i/.style={->,draw=rust,line width=1pt,dash pattern=on 3pt off 2pt,
    shorten <=3.5pt,shorten >=3.5pt},
  l/.style={font=\footnotesize,fill=white,inner sep=1.5pt}]
\begin{scope}
\foreach \k in {0,...,5} \coordinate (a\k) at (90+60*\k:2);
\coordinate (ac) at (0,0);
\draw[e] (a0)--node[l]{$u_1$}(a1); \draw[e] (a1)--node[l]{$u_3$}(a2);
\draw[e] (a2)--node[l]{$-u_5$}(a3); \draw[e] (a3)--node[l]{$u_1$}(a4);
\draw[e] (a4)--node[l]{$u_3$}(a5); \draw[e] (a5)--node[l]{$-u_6$}(a0);
\draw[i] (a3)--node[l]{$u_2$}(ac); \draw[i] (ac)--node[l]{$u_4$}(a0);
\foreach \k in {0,...,5,c} \node[v] at (a\k) {};
\node at (-.95,0) {$P$}; \node at (.95,0) {$Q$};
\node[font=\small] at (0,-2.7) {equal turns};
\end{scope}
\begin{scope}[xshift=6.4cm]
\foreach \k in {0,...,5} \coordinate (b\k) at (90+60*\k:2);
\coordinate (bc) at (0,0);
\draw[e] (b0)--node[l]{$u_2$}(b1); \draw[e] (b1)--node[l]{$u_4$}(b2);
\draw[e] (b2)--node[l]{$-u_5$}(b3); \draw[e] (b3)--node[l]{$u_2$}(b4);
\draw[e] (b4)--node[l]{$u_4$}(b5); \draw[e] (b5)--node[l]{$u_6$}(b0);
\draw[i] (b3)--node[l]{$u_1$}(bc); \draw[i] (bc)--node[l]{$u_3$}(b0);
\foreach \k in {0,...,5,c} \node[v] at (b\k) {};
\node at (-.95,0) {$P$}; \node at (.95,0) {$Q$};
\node[font=\small] at (0,-2.7) {opposite turns};
\end{scope}
\end{tikzpicture}
\caption{The pentagons $P$ and $Q$, with their steps reordered, glued along two
edges (dashed). On the right, $Q$ is followed backwards. In each case the
colour goes twice around the three colours along the outer hexagon, so it changes in the same way along
its six edges. The drawing is only schematic.}
\label{fig:pentagons}
\end{figure}

\begin{proof}
\emph{The directions.} All seven vectors have length one, because
$(n^2-1)+(3n^2+1)=(4n^2-1)+1=4n^2$. Let
\[
\varphi=\arcsin\frac1{2n},\qquad \psi=\arcsin\frac1n,\qquad
\vartheta=\arccos\frac{\sqrt{n^2-1}}{2n}.
\]
The lines spanned by $u_2,u_4$ make the angles $\pm\varphi$ with the real axis,
those of $u_5,u_6$ the angles $\pm\psi$, those of $u_1,u_3$ the angles
$\pm\vartheta$, and that of $u_7$ is vertical. Since $n\ge3$, we have
$0<\varphi<\psi<\frac\pi9$ and $\frac\pi3<\vartheta<\frac{7\pi}{18}$, so the
seven lines are distinct.

Three unit vectors with sum zero lie on three lines making angles of
$\frac\pi3$ with one another. Any two of the lines of $u_2,u_4,u_5,u_6$ make an angle
of at most $2\psi<\frac\pi3$, so at most one of these vectors can occur. Any two of the
lines of $u_1,u_3,u_7$ make an angle $\frac\pi2-\vartheta$ or $\pi-2\vartheta$, both
less than~$\frac\pi3$, so again at most one of them can occur. Hence there is no
triangle.

The smallest angle between two of the seven lines is $\psi-\varphi$. Indeed, it is
less than $2\varphi$, because
$\sin3\varphi=3\sin\varphi-4\sin^3\varphi>2\sin\varphi=\sin\psi$, and the other
angles are $\psi+\varphi$, $2\psi$ and angles larger than $\frac\pi9$. It decreases
as $n$ increases, because $x\mapsto\arcsin2x-\arcsin x$ is increasing on
$(0,\frac12)$. Hence no two of the sets $U_n$ are congruent.

\emph{Four colours.} Four colours suffice by Theorem~\ref{thm:main-four}.

\emph{Turns.} Let $c:G\to\Z/3$ be a proper colouring of $\Gamma(U_n)$. Along each
step the colour changes by $1$ or $-1$ modulo~$3$. Call the sum of these changes
along a closed walk its \emph{turn}; it is three times the winding number of Krebs
and Sankar~\cite[Definition~3.5]{KS}. The turn is a multiple of $3$, has the same
parity as the number of steps, and is at most that number in absolute value. A closed
walk of four steps therefore has turn $0$, one of five steps has turn $3$ or $-3$, and
if one of six steps has turn $6$ or $-6$, then its six changes are equal.

Because quadrilaterals have turn $0$, two consecutive steps of a walk can be
exchanged without altering the sum of the changes. The turn of a closed walk
therefore depends only on its starting point and on its steps, not on their order.
It does not depend on the starting point either. To see this, take a step $s$, follow
the translated walk, then take the step $-s$, and move $s$ to the end: the turn is that
of the walk before translation.

\emph{Two pentagons.} Consider the closed walks $P$ and $Q$ with steps
\[
P:\ u_1,\,u_3,\,u_2,\,u_4,\,-u_5,\qquad\qquad
Q:\ u_1,\,u_3,\,-u_2,\,-u_4,\,-u_6 .
\]
Let $p,q\in\{3,-3\}$ be their turns and put $\varepsilon=p/3$.

If $q=p$, follow $P$ and then $Q$. The steps $u_2,u_4$ cancel $-u_2,-u_4$, and the
hexagon with steps $u_1,u_3,-u_5,u_1,u_3,-u_6$ has turn $p+q=6\varepsilon$
(Figure~\ref{fig:pentagons}, left). Hence each of the steps $u_1$, $u_3$ and $-u_5$
changes the colour by $\varepsilon$, from every point of~$G$. Together they contribute
$3\varepsilon$ to the turn of~$P$, which is itself $3\varepsilon$. The other two steps,
$u_2$ followed by $u_4$, therefore contribute $0$, and $c(x+\beta)=c(x)$ for all
$x\in G$.

If $q=-p$, follow $P$ and then $Q$ backwards. The steps $u_1,u_3$ cancel, and the
hexagon with steps $u_2,u_4,-u_5,u_2,u_4,u_6$ has turn $p-q=6\varepsilon$
(Figure~\ref{fig:pentagons}, right). Hence $u_2$ and $u_4$ always change the colour by
$\varepsilon$, and $c(x+\beta)=c(x)+2\varepsilon$ for all $x\in G$.

In both cases $c(x+\beta)-c(x)$ is constant. Since $3$ divides $n$, it follows
that $c(x+n\beta)=c(x)$, which is impossible because $n\beta=u_7$ is a step.
\end{proof}

\begin{proposition}\label{prop:family-rank}
For $n\ge3$ the rank of $U_n$ is three if $3n^2+1$ is a square and four otherwise.
It is three for infinitely many multiples $n$ of~$3$, the smallest being $n=15$.
\end{proposition}

\begin{proof}
By~\eqref{eq:family}, the rational span of $U_n$ is also spanned by
\[
\sqrt{n^2-1},\qquad \sqrt{4n^2-1},\qquad i,\qquad i\sqrt{3n^2+1},
\]
which are $n(u_1+u_3)$, $n(u_2-u_4)$, $u_7$ and $n(u_1-u_3)$. The two real numbers
are linearly independent over~$\Q$: otherwise their product would be rational, but
\[
(2n^2-2)^2<(n^2-1)(4n^2-1)=4n^4-5n^2+1<(2n^2-1)^2 .
\]
The two imaginary numbers are linearly dependent over~$\Q$ exactly when $3n^2+1$ is
a square.

For $n=3,6,9,12$ the number $3n^2+1$ is $28,109,244,433$, and for $n=15$ it is
$26^2$. If $3n^2+1=m^2$ and $3$ divides $n$, then
$3(26n+15m)^2+1=(45n+26m)^2$ and $3$ divides $26n+15m$.
\end{proof}

\subsection*{A drawing with seventeen points}

By the de Bruijn--Erd\H os theorem~\cite{BE}, a finite part of $\Gamma(U_3)$ already
needs four colours. For integers $a,b,c,d$ let
\[
[a,b,c,d]=\frac{2\sqrt2\,a+\sqrt{35}\,b}6+\frac{c+2\sqrt7\,d}6\,i .
\]
For $n=3$ the seven steps are
$u_1,u_3=[1,0,0,\pm1]$, $u_2=[0,1,1,0]$, $u_4=[0,-1,1,0]$, $u_5,u_6=[2,0,\pm2,0]$ and
$u_7=[0,0,6,0]$. The vertices of the drawing in Figure~\ref{fig:drawing} are
\begin{equation}\label{eq:drawing}
\begin{gathered}
z_0,z_6=[0,0,\pm3,0],\quad z_1,z_5=[0,1,\pm2,0],\quad z_2,z_4=[0,0,\pm1,0],\quad
z_3=[0,1,0,0],\\
r_\pm=[2,0,\pm1,0],\quad l_\pm=[-2,0,\pm1,0],\quad v=[-2,1,0,0],\\
e_\pm=[1,0,\pm1,1],\quad w_\pm=[-1,0,\pm1,1],\quad t=[-1,1,0,1].
\end{gathered}
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=6.6cm,y=6.6cm,line cap=round,line width=.6pt,
  p/.style={font=\footnotesize,inner sep=3.5pt}]
\draw[black!45]
  (0.0000,0.5000)--(0.9428,0.1667) (0.0000,0.5000)--(-0.9428,0.1667)
  (0.9860,0.3333)--(0.0432,0.0000) (0.0000,0.1667)--(0.9428,-0.1667)
  (0.0000,0.1667)--(-0.9428,-0.1667) (0.0000,-0.1667)--(0.9428,0.1667)
  (0.0000,-0.1667)--(-0.9428,0.1667) (0.9860,-0.3333)--(0.0432,0.0000)
  (0.0000,-0.5000)--(0.9428,-0.1667) (0.0000,-0.5000)--(-0.9428,-0.1667)
  (0.4714,1.0486)--(-0.4714,0.7153) (0.4714,0.7153)--(-0.4714,1.0486);
\draw[ink]
  (0.0000,0.1667)--(0.4714,1.0486) (0.0000,0.1667)--(-0.4714,1.0486)
  (0.9860,0.0000)--(0.5146,0.8819) (0.0000,-0.1667)--(0.4714,0.7153)
  (0.0000,-0.1667)--(-0.4714,0.7153) (0.9428,0.1667)--(0.4714,1.0486)
  (0.9428,-0.1667)--(0.4714,0.7153) (-0.9428,0.1667)--(-0.4714,1.0486)
  (-0.9428,-0.1667)--(-0.4714,0.7153) (0.0432,0.0000)--(0.5146,0.8819);
\draw[rust]
  (0.0000,0.5000)--(0.9860,0.3333) (0.9860,0.3333)--(0.0000,0.1667)
  (0.0000,0.1667)--(0.9860,0.0000) (0.9860,0.0000)--(0.0000,-0.1667)
  (0.0000,-0.1667)--(0.9860,-0.3333) (0.9860,-0.3333)--(0.0000,-0.5000)
  (-0.9428,0.1667)--(0.0432,0.0000) (-0.9428,-0.1667)--(0.0432,0.0000)
  (-0.4714,1.0486)--(0.5146,0.8819) (-0.4714,0.7153)--(0.5146,0.8819);
\draw[line width=1.2pt] (0,.5) to[bend right=24] (0,-.5);
\fill (0.0000,0.5000) circle[radius=1.6pt] node[p,above] {$z_0$};
\fill (0.9860,0.3333) circle[radius=1.6pt] node[p,right] {$z_1$};
\fill (0.0000,0.1667) circle[radius=1.6pt] node[p,above left] {$z_2$};
\fill (0.9860,0.0000) circle[radius=1.6pt] node[p,right] {$z_3$};
\fill (0.0000,-0.1667) circle[radius=1.6pt] node[p,below left] {$z_4$};
\fill (0.9860,-0.3333) circle[radius=1.6pt] node[p,right] {$z_5$};
\fill (0.0000,-0.5000) circle[radius=1.6pt] node[p,below] {$z_6$};
\fill (0.9428,0.1667) circle[radius=1.6pt] node[p,right] {$r_+$};
\fill (0.9428,-0.1667) circle[radius=1.6pt] node[p,right] {$r_-$};
\fill (-0.9428,0.1667) circle[radius=1.6pt] node[p,left] {$l_+$};
\fill (-0.9428,-0.1667) circle[radius=1.6pt] node[p,left] {$l_-$};
\fill (0.0432,0.0000) circle[radius=1.6pt] node[p,below] {$v$};
\fill (0.4714,1.0486) circle[radius=1.6pt] node[p,above] {$e_+$};
\fill (0.4714,0.7153) circle[radius=1.6pt] node[p,above right] {$e_-$};
\fill (-0.4714,1.0486) circle[radius=1.6pt] node[p,above] {$w_+$};
\fill (-0.4714,0.7153) circle[radius=1.6pt] node[p,left] {$w_-$};
\fill (0.5146,0.8819) circle[radius=1.6pt] node[p,right] {$t$};
\end{tikzpicture}
\caption{Seventeen points which need four colours. All $33$ pairs at distance one are
joined: ten in the directions $u_1,u_3$ (dark), ten in the directions $u_2,u_4$ (red),
twelve in the directions $u_5,u_6$ (grey), and the pair $z_0z_6$ in the
direction~$u_7$. This last edge is drawn as an arc because the segment contains $z_2$
and~$z_4$. Edges may cross or pass close to a vertex without meeting it.}
\label{fig:drawing}
\end{figure}

\begin{proposition}\label{prop:drawing}
Exactly $33$ pairs of the $17$ points~\eqref{eq:drawing} are at distance one. Their
directions are those of $U_3$, and each of the seven occurs. The graph formed by these
pairs has no triangle and has chromatic number four. Removing any one of its edges
makes it $3$-colourable.
\end{proposition}

\begin{proof}
\emph{Distances.} If two of the points differ by $[a,b,c,d]$, the square of their
distance is
\[
\tfrac1{36}\bigl(8a^2+35b^2+c^2+28d^2+4ab\sqrt{70}+4cd\sqrt7\bigr).
\]
Since $1$, $\sqrt7$ and $\sqrt{70}$ are linearly independent over~$\Q$, it equals $1$
exactly when
\[
ab=cd=0\quad\text{and}\quad 8a^2+35b^2+c^2+28d^2=36 .
\]
The solutions are $\pm[1,0,0,\pm1]$, $\pm[0,1,\pm1,0]$, $\pm[2,0,\pm2,0]$ and
$\pm[0,0,6,0]$, which are the vectors $\pm u_j$. Counting the differences of these four
kinds in~\eqref{eq:drawing} gives $10+10+12+1=33$ edges. There is no triangle, and four
colours are enough, by Theorem~\ref{thm:seven}.

\emph{Three colours fail.} Suppose that the drawing has a $3$-colouring $c$, and denote
a closed walk in the drawing by the sequence of its vertices. The map $\rho$ that
exchanges $z_j$ with $z_{6-j}$ and the signs $+$ and $-$, and fixes $v$ and $t$, changes
the sign of the third coordinate. It is therefore an automorphism of the graph. Each of
the pentagons
\begin{align*}
A_1&=l_+w_+z_2z_1z_0, & A_2&=l_-w_-z_4z_3z_2, &
A_3&=z_2e_+r_+z_4z_3, & A_4&=z_4e_-r_-z_6z_5
\end{align*}
has the same turn $p$ as $A_0=l_+w_+z_2l_-v$, because it differs from it by quadrilaterals.
As sums of oriented edges,
\begin{align*}
A_1&=A_0-z_0z_1vl_+-z_1z_2l_-v,\\
A_2&=A_0-z_2z_3tw_+-z_3z_4w_-t+l_+vtw_+-l_-vtw_-,\\
A_3&=A_2-z_2l_-w_-e_+-z_4r_+e_+w_-,\\
A_4&=A_0-z_4z_5vl_+-z_5z_6l_-v+z_2r_-z_6l_--z_4l_+w_+e_--z_2r_-e_-w_+ .
\end{align*}
Applying $\rho$, we see that the pentagons
\begin{align*}
B_1&=l_-w_-z_4z_5z_6, & B_2&=l_+w_+z_2z_3z_4, &
B_3&=z_4e_-r_-z_2z_3, & B_4&=z_2e_+r_+z_0z_1
\end{align*}
all have the same turn $q$. Put $\varepsilon=p/3$.

If $q=p$, combine $A_1$ with $B_4$, then $A_2$ with $B_3$, then $A_4$ with $B_1$. In each
case the two pentagons follow a common path of two edges in opposite directions. This
path cancels, and the hexagons
\[
l_+w_+z_2e_+r_+z_0,\qquad l_-w_-z_4e_-r_-z_2,\qquad l_-w_-z_4e_-r_-z_6
\]
have turn $6\varepsilon$, so the colour changes by $\varepsilon$ along each of their
edges. Three of these edges belong to $A_1$, three to $A_2$ and three to~$A_4$. The
changes along the remaining paths $z_2z_1z_0$, $z_4z_3z_2$ and $z_6z_5z_4$ therefore have
sum~$0$, and $c(z_0)=c(z_6)$.

If $q=-p$, combine $A_2$ with $B_1$ followed backwards, and $A_1$ with $B_2$ followed
backwards. The hexagons
\[
z_6z_5z_4z_3z_2l_-,\qquad z_4z_3z_2z_1z_0l_+
\]
have turn $6\varepsilon$. The six changes along the path $z_6z_5\ldots z_0$ are therefore
equal, their sum is $6\varepsilon$, and again $c(z_0)=c(z_6)$. In both cases we have a
contradiction, since $z_0$ and $z_6$ are joined.

\emph{Every edge is needed.} For each of the $33$ edges, the Lean file
\texttt{SmallDrawing.lean}~\cite{UD} lists a $3$-colouring of the $17$ points for which
this edge is the only one whose ends have the same colour.
\end{proof}

Exoo and Ismailescu~\cite{EI} also found a triangle-free graph with $17$ vertices and $31$
edges of length one that needs four colours. In the position given by \cite[Table~5]{SF}, its
edges have $13$ directions. It is not isomorphic to a subgraph of our drawing, which needs all
of its $33$ edges. We do not claim that $17$ is the least
possible number of vertices.

\begin{remark}\label{rem:triangle-rank-three}
There are also seven directions of rank three which contain a triangle and need four
colours. With $\omega=\frac{-1+i\sqrt3}2$, let $S_7$ consist of $1,\omega,\omega^2$ and
\[
\frac{\sqrt{33}-i\sqrt3}6,\qquad
\frac{11\sqrt{33}+37i\sqrt3}{90},\qquad
\frac{\sqrt{33}-4i\sqrt3}9,\qquad
\frac{\sqrt{33}+17i\sqrt3}{30}.
\]
Put $h=\omega-\omega^2=i\sqrt3$ and $\tau=\frac{\sqrt{33}-13i\sqrt3}{90}$. The last four
steps are
\begin{equation}\label{eq:seven}
15\tau+2h,\qquad 11\tau+2h,\qquad 10\tau+h,\qquad 3\tau+h,
\end{equation}
and $\tau\in G$ because $2(15-11)-(10-3)=1$. In a $3$-colouring $c$, the points $x$ and $x+h$
have the same colour, because both are joined to $x+\omega$ and to $x-\omega^2$, which are
joined to each other. Hence $m\mapsto c(m\tau)$ would give different colours to integers at
distance $3$, $10$, $11$ or $15$. This is impossible: take the two pentagons with steps $15,10,-11,-11,-3$ and $15,3,3,-11,-10$. As in the proof of
Theorem~\ref{thm:seven}, if their turns are equal, the colour changes in the same way along the six edges of
the hexagon $15,15,3,-11,-11,-11$. If they are opposite, this is true for the hexagon
$10,10,-11,-3,-3,-3$, and the first pentagon then gives the change along $15$. In both cases the changes of colour along $3$ and along $15$ are constant and equal, but $15=5\cdot3$, and five equal changes of $\pm1$ add up
to the opposite change modulo~$3$. A subgraph of $\Gamma(S_7)$ with $42$ vertices and $78$
edges already needs four colours. Up to a translation, its points are listed in
\texttt{Drawing.lean}~\cite{UD}.
\end{remark}

\section{Characters, extension and rank two}\label{sec:tools}

For $q\in\{3,4\}$ let $I_q\subset\Q/\Z$ be the set of the classes of the rational numbers $x$ with
$\frac1q\le x\le1-\frac1q$. A character $\theta:\C\to\Q/\Z$ is \emph{$q$-good} for $S$
if $\theta(s)\in I_q$ for every $s\in S$. Since $I_q=-I_q$, replacing a step by
its opposite changes nothing, and since $I_3\subset I_4$, a $3$-good character is
$4$-good. When $\theta$ is clear, we also call $\theta(z)$ the \emph{angle} of $z$.
Lemma~\ref{lem:shift}(1), Lemma~\ref{lem:quadrangle-separate} and the last claim of
Lemma~\ref{lem:reduction-relations} are used only in the supplement.

\begin{lemma}\label{lem:bands}
If $S$ has a $q$-good character, then $\Gamma(S)$ has a proper $q$-colouring.
\end{lemma}

\begin{proof}
Let $t(x)\in[0,1)$ represent $\theta(x)$ and give $x$ the colour
$\lfloor q\,t(x)\rfloor$. If $y=x+s$ with $s\in S$, then
$q\,t(y)-q\,t(x)\in[qk+1,qk+q-1]$ for some integer $k$. The integer parts of
$q\,t(x)$ and $q\,t(y)$ then also differ by an integer of this interval, which is
not a multiple of $q$.
\end{proof}

A \emph{relation} between vectors $z_1,\dots,z_m$ is a nonzero $v\in\Z^m$ with
$\sum v_jz_j=0$. Its \emph{length} is $|v|=\sum|v_j|$.

\begin{lemma}\label{lem:extension}
Let $H$ be a subgroup of $\C$, let $\chi:H\to\Q/\Z$ be additive, let
$z_1,\dots,z_m\in\C$ and $x_1,\dots,x_m\in\Q/\Z$. There is a character $\theta$
extending $\chi$ with $\theta(z_j)=x_j$ for all $j$ if and only if
\[
\sum_jv_jx_j=\chi\Bigl(\sum_jv_jz_j\Bigr)
\quad\text{for every }v\in\Z^m\text{ with }\sum_jv_jz_j\in H .
\]
\end{lemma}

\begin{proof}
The condition says that $h+\sum v_jz_j\mapsto\chi(h)+\sum v_jx_j$ is well defined
on the group generated by $H$ and the $z_j$. An additive map from a subgroup of
$\C$ to the divisible group $\Q/\Z$ extends to $\C$.
\end{proof}

The vectors $v\in\Z^m$ with $\sum v_jz_j\in H$ are the \emph{relations modulo
$H$}. When they are all multiples of a single one, it is enough to know its length.

\begin{lemma}\label{lem:one-relation}
In Lemma~\ref{lem:extension}, suppose that the relations modulo $H$ form a cyclic
group generated by $v$, possibly zero. If $v=0$ or $|v|(1-\frac2q)\ge1$, then
$\chi$ extends to a character with $\theta(z_j)\in I_q$ for all $j$.
\end{lemma}

\begin{proof}
If $v=0$, Lemma~\ref{lem:extension} allows any values $x_j\in I_q$. Otherwise, as the
$x_j$ run over $[\frac1q,1-\frac1q]$, the sum $\sum v_jx_j$ runs over an
interval of length $|v|(1-\frac2q)$, whose rational points represent every element
of $\Q/\Z$.
\end{proof}

Thus a generator of length at least three is enough for three colours, and one of
length at least two for four colours.

Adding $f/q$ to a character, where $f:G\to\Z/q$ is additive, moves its values by
multiples of $\frac1q$. We use this with $q=3$ for three colours, and with half-turns
for four.

\begin{lemma}\label{lem:shift}
Let $x\in\Q/\Z$.
\begin{enumerate}
\item One of $x,x+\frac13,x+\frac23$ lies in $I_3$, and two of them do if $3x=0$.
\item One of $x,x+\frac12$ lies in $I_4$.
\end{enumerate}
\end{lemma}

\begin{proof}
The arcs $I_3$ and $I_4$ are closed, of lengths $\frac13$ and $\frac12$. If
$3x=0$, the three points are $0,\frac13,\frac23$.
\end{proof}

\begin{lemma}\label{lem:quadrangle-separate}
Let $H$ be a subgroup of $\C$ and $z\notin H$. Some character is zero on $H$ and takes $z$
into $I_3$.
\end{lemma}

\begin{proof}
Let $m\ge2$ be the order of $z$ modulo $H$, possibly infinite. Put $a=\frac12$ if $m$ is even or
infinite, and $a=\frac{m-1}{2m}$ if $m$ is odd. Then $|a-\frac12|\le\frac16$, and $ma\in\Z$ if
$m$ is finite. Hence $h+kz\mapsto ka$ defines a character of $H+\Z z$, which extends to
$\C$ by Lemma~\ref{lem:extension}.
\end{proof}

When all the steps lie in one imaginary quadratic field, the next result was conjectured by
D.~Cohen~\cite{Coh} and proved by Gal\'an~\cite{Ga} by reduction at a ramified prime.
Tolmachev~\cite[Lemma~3]{To} and Cr-Chromium-24 (\cite[Section~7]{Cr5}, \cite[Section~1]{Cr6}) extended
it to rank two. We give the argument in our notation.

\begin{proposition}\label{prop:plane}
Directions of rank at most two have a $3$-good character. In particular three
colours are enough for them.
\end{proposition}

\begin{proof}
If the steps have no relation, give the value $\frac12$ to each of them. This
covers rank one, and rank two with two steps. Otherwise divide all steps by one of
them, so that $1\in S$, and choose a step $v\ne\pm1$. Every step is $x+yv$ with
$x,y\in\Q$, and
\[
x^2+2xy\operatorname{Re}v+y^2=1 .
\]
If $\operatorname{Re}v$ were irrational, we would have $xy=0$ for every step, the only
steps would be $1$ and $v$ up to sign, and there would be no relation. Hence
$\operatorname{Re}v$ is rational, and
$(\operatorname{Im}v)^2=1-(\operatorname{Re}v)^2=Dm^2$ with $m\in\Q$ and $D$ a
squarefree positive integer. Every step has the form $a+bi\sqrt D$ with $a,b\in\Q$
and $a^2+Db^2=1$. Write $a=A/C$ and $b=B/C$ with integers $A,B,C$ without common
factor, so that $A^2+DB^2=C^2$.

If $D>1$, let $p$ be a prime factor of $D$. It does not divide $C$: otherwise $p$
would divide $A$, then $p^2$ would divide $DB^2$, and $p$ would divide $B$. Hence
$A\equiv\pm C$ and $a\equiv\pm1$ modulo $p$. A relation between the steps is also a
relation between their real parts, so by Lemma~\ref{lem:extension} there is a
character sending each step to $\frac1p\lfloor\frac p2\rfloor$ times the sign of
$a$ modulo $p$. This lies in $I_3$.

If $D=1$, then $C$ is odd and exactly one of $A,B$ is odd, so $a+b$ is a quotient
of odd integers. A relation between the steps is also a relation between these numbers,
so its coefficients have an even sum. We can therefore give the value $\frac12$ to
every step.
\end{proof}

A \emph{plane} is a two-dimensional rational subspace of $\C$. Three steps in
a plane make all its scalar products rational, and this constrains the steps
outside it. Cr-Chromium-24~\cite{Cr6} uses a similar second plane for the sets with a triangle.

\begin{lemma}\label{lem:reduction-planes}
\begin{enumerate}
\item A rational subspace of $\C$ on which all scalar products are rational has
dimension at most two.
\item If a plane $P$ contains three steps, all scalar products of elements of $P$
are rational.
\item If moreover $S$ has rank three, all the steps outside $P$ lie in a second
plane.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $u,v$ be independent over $\Q$ in this subspace. They are independent over
$\R$: otherwise $v=\frac{\dotp uv}{\dotp uu}u$, a rational multiple of $u$. Every
$z$ in the subspace is then $xu+yv$ with $x,y$ real, and $x,y$ solve the linear system
with coefficients $\dotp uu,\dotp uv,\dotp vv$ and right-hand sides
$\dotp zu,\dotp zv$, so they are rational.

(2) Let $a,b,c$ be steps in $P$. No two of them are proportional, so
$c=xa+yb$ with $x,y$ rational and nonzero. From $1=x^2+y^2+2xy\dotp ab$ we see that
$\dotp ab$ is rational, and $a,b$ generate $P$.

(3) Let $V$ be the rational span of $S$ and let $w$ be a step outside $P$. For any step
$s$ outside $P$, write $s=p+xw$ with $p\in P$ and $x$ rational, $x\ne0$. By
(2), the equality $1=\dotp pp+2x\dotp pw+x^2$ shows that $\dotp pw$ is rational, so
$\dotp sw=\dotp pw+x$ is rational too. Thus all the steps outside $P$ lie in
$V_w=\{z\in V:\dotp zw\in\Q\}$. If $V_w$ were equal to $V=P\oplus\Q w$, all scalar
products on $V$ would be rational by (2), contradicting (1). Hence $V_w$ has dimension at
most two.
\end{proof}

We say that $S$ \emph{has a triangle} if three vectors of $\pm S$ have sum zero. Since
the steps have length one, a relation between them obeys a strict triangle inequality.

\begin{lemma}\label{lem:reduction-relations}
Let $v$ be a relation between the steps. Then $2|v_s|<|v|$ for every step $s$. If
$S$ has no triangle, then $|v|\ge5$.
\end{lemma}

\begin{proof}
Fix $s$. The scalar product of $\sum_tv_tt=0$ with $s$ gives
$v_s=-\sum_{t\ne s}v_t\dotp ts$, where $|\dotp ts|<1$ because $t\ne\pm s$. Some
$v_t$ with $t\ne s$ is not zero, because $v\ne0$ and no nonzero multiple of $s$ is
zero. Hence $|v_s|<\sum_{t\ne s}|v_t|$, which is the first claim.

Suppose now that $|v|\le4$. The first claim gives $|v_s|\le1$ for all $s$, and then
$|v|\ge3$. Hence three or four vectors of $\pm S$, coming from distinct steps, have sum
zero. Three are excluded by the absence of a triangle. If $a+b+c+d=0$ with
$|a|=|b|=|c|=|d|=1$, then
\[
(a+b)(a+c)(a+d)=a^2(a+b+c+d)
  +abcd\Bigl(\frac1a+\frac1b+\frac1c+\frac1d\Bigr)=0 ,
\]
because the last factor is the complex conjugate of $a+b+c+d$. Hence two of the four
vectors are opposite, which is impossible for distinct steps.
\end{proof}

A \emph{quadratic form} on a free abelian group is a homogeneous polynomial of
degree two in the coordinates of a basis. It is \emph{primitive} if its
coefficients are integers without common factor.

When the rank is at least three, the scalar products on $G$ are not all rational. This gives
two independent quadratic forms that are constant on the steps, and they do not depend on the prime number $p$ below. We
use $p=2$ in Section~\ref{sec:rankthree} and $p=3$ in the supplement~\cite{Su}.
Over the field $\Z/p$, including $p=2$, a quadratic form that vanishes at every point
is zero: its coefficients are combinations of its values at the basis vectors and at
the sums of two of them.

\begin{lemma}\label{lem:reduction-conics}
Suppose that $S$ has rank at least three. There are quadratic forms $F$ and $K$ on
$G$ with integer coefficients, and an integer $C>0$, such that $F(s)=0$ and
$K(s)=C$ for every step $s$, and such that for every prime number $p$
\begin{enumerate}
\item $F$ is not zero modulo $p$;
\item if $p$ divides $C$, then $F$ and $K$ are linearly independent modulo $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:reduction-planes}(1) two steps $s,t$ have an irrational scalar
product. Choose $\Q$-linear maps $\lambda,\mu:\R\to\Q$ with $\lambda(1)=0$,
$\lambda(\dotp st)\ne0$ and $\mu(1)=1$. On $G$, the functions $\lambda(|x|^2)$ and
$\mu(|x|^2)$ are quadratic forms with rational coefficients, equal to $0$ and to
$1$ on the steps. The first is not zero, since its value at $s+t$ is
$2\lambda(\dotp st)$. A multiple of it is primitive, and we call it $F$. A multiple
of the second has integer coefficients and takes the same positive value at all
the steps. Among all quadratic forms with integer coefficients having this
property, let $K$ be one for which the common value $C$ is smallest.

Since $F$ is primitive, (1) holds. Let $p$ divide $C$ and let $aF+bK$ be zero modulo
$p$. If $p$ does not divide $b$, we may take $b=1$. Then $(aF+K)/p$ has integer
coefficients and takes the value $C/p$ on the steps, contradicting the choice of $K$. Hence
$p$ divides $b$, so $aF$ is zero modulo $p$, and $p$ divides $a$ by (1).
\end{proof}

\section{Two bits and layers}\label{sec:eight}

With $\omega=\frac{-1+i\sqrt3}2$ as before, the seven directions of the Moser spindle are
$1,\omega,\omega^2$, their images $\eta,\eta\omega,\eta\omega^2$ under a rotation with
$|\eta-1|=1/\sqrt3$, and the unit vector $u=(1-\omega)(\eta-1)$. Put $1,\omega,\eta,\eta\omega$ in
one family and $\omega^2,\eta\omega^2,u$ in the other. Neither family has a relation, so in the
group generated by a family the parity of the sum of the coordinates changes at every step of this
family. Copy this parity on each coset of that group in $G$. The two parities together give four
colours. In this section we describe such pairs of parities in general, and show how to add one
more step to them.

\begin{remark}\label{rem:spindle}
Three colours are enough when $|S|\le r+2$ \cite{To,Cr5}, but the condition $|S|\le r+3$ is not
sufficient. The seven directions of
the spindle have rank four, hence three independent relations, and they need four colours.
\end{remark}

\subsection{Two bits}

\begin{lemma}\label{lem:half}
Let $A$ be a finite set of vectors. Some character is equal to $\frac12$ at every element of
$A$ if and only if the sum of the coefficients of every relation between elements of $A$ is
even. In particular there is one if $A$ is linearly independent over $\Q$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:extension} with $H=0$. The condition is that $\frac12\sum_{z\in A}v_z$ is zero
in $\Q/\Z$ for every relation $v$.
\end{proof}

\begin{definition}\label{def:two-bits}
\emph{Two bits} for $S$ are an additive map $f:G\to\Z/2$ and a character $\beta$ such that
$\beta(s)=\frac12$ for every step $s$ with $f(s)=0$.
\end{definition}

The map $f$ is chosen first, and Lemma~\ref{lem:half} then has to be applied only to the steps
where $f$ is zero.

\begin{lemma}\label{lem:two-bits}
Suppose that $S=A\cup B$, that a character $\alpha$ is equal to $\frac12$ on $A$, and that a
character $\beta$ is equal to $\frac12$ on $B$. Then $\Gamma(S)$ has a proper
$4$-colouring. In particular this is true if $S$ has two bits.
\end{lemma}

\begin{proof}
Cut the circle $\Q/\Z$ into the images of $[0,\frac12)$ and $[\frac12,1)$, which are
exchanged by adding $\frac12$. Colour $x$ by the pair of halves containing $\alpha(x)$ and
$\beta(x)$. The first entry of the pair changes along every step of $A$, and the second
along every step of $B$.

Let $f,\beta$ be two bits for $S$. By Lemma~\ref{lem:extension}, the additive map $f/2$ from
$G$ to $\Q/\Z$ extends to a character. It is equal to $\frac12$ on the steps with $f(s)=1$.
Take these steps for $A$ and the others for $B$.
\end{proof}

\subsection{Layers}

\begin{lemma}\label{lem:layers}
Let $s\in S$ and let $H$ be the group generated by $S\setminus\{s\}$. Suppose that $s\notin H$ and
that $S\setminus\{s\}=A\cup B$, where some character is equal to $\frac12$ on $A$ and some character
is equal to $\frac12$ on $B$. Then $\Gamma(S)$ has a proper $4$-colouring.
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:two-bits}, there are maps $g_1,g_2:H\to\Z/2$ such that $g_1$
changes along every step of $A$ and $g_2$ along every step of $B$. Let $n\ge2$ be the order of $s$
modulo $H$, possibly infinite. Every point of $G$ is $h+is$ for a unique $h\in H$ and a unique
integer $i$, with $0\le i<n$ if $n$ is finite. Its colour is
\[
\bigl(g_1(h),\,g_2(h)+i\bigr)\ \text{ if } i\ne n-1,\qquad
\bigl(g_1(h+ns)+1,\,g_2(h)+i\bigr)\ \text{ if } i=n-1 .
\]
A step of $A$ or $B$ does not change $i$. It changes the first entry if it is in $A$ and the second
one if it is in $B$. The step $s$ changes the second entry if $i\ne n-1$. If $i=n-1$, it leads
from $h+(n-1)s$ to the point $h+ns$ of $H$, and the first entry goes from $g_1(h+ns)+1$ to
$g_1(h+ns)$.
\end{proof}

The set $S\setminus\{s\}$ of this lemma has two such parts $A$ and $B$ as soon as it has two bits, by
the proof of Lemma~\ref{lem:two-bits}.

\section{Eight directions of rank three}\label{sec:rankthree}

The seven directions of Remark~\ref{rem:triangle-rank-three} have a simple proper
$4$-colouring. In the basis $1,\omega,\tau$ of $G$, give the point
$x_1+x_2\omega+x_3\tau$ the two bits $x_1+x_2$ and $x_1+x_3$ modulo $2$. By
\eqref{eq:seven}, each of the seven steps changes at least one of them. Two additive
maps to $\Z/2$ are not enough when a step is twice an element of $G$, since both are
zero on it. Such steps exist: if $n_1,n_2$ are unit vectors with $\dotp{n_1}{n_2}=\frac78$, then $2(n_1-n_2)$ has
length one. The angles of such steps have to be chosen before any half-turn is added,
and the question is how many angles can be chosen at the same time.

\begin{theorem}\label{thm:rankthree}
If $S$ has rank three and at most eight directions, then $\Gamma(S)$ has a proper
$4$-colouring.
\end{theorem}

In this section $S$ has rank three, and $V$ is its rational span, of dimension three.
Write $\bar x$ for the class of $x\in G$ in $G/2G$, a vector space of dimension three
over $\mathbb F_2$. A step $s$ is \emph{even} if $\bar s=0$ and \emph{odd} otherwise.
Let $T$ be the set of even steps and $N$ the set of odd steps. The classes of $N$
generate $G/2G$.

Recall from Definition~\ref{def:two-bits} that two bits for $S$ are an additive map
$f:G\to\Z/2$ and a character equal to $\frac12$ on every step where $f$ is zero. Four
colours are then enough (Lemma~\ref{lem:two-bits}). Once $f$ is chosen, the character
exists if the steps where $f$ is zero are linearly independent over $\Q$
(Lemma~\ref{lem:half}), for instance if there are at most two of them.

\subsection{The law of cosines modulo two}

The steps where the first bit is zero are not always independent. To apply
Lemma~\ref{lem:half} we then have to know the parity of a relation between three unit vectors,
which amounts to a triangle with integer sides. The triangle with sides $2,3,4$ has an odd
perimeter, and its cosines $-\frac14,\frac{11}{16},\frac78$ all have even denominators. This is a
consequence of the law of cosines.

\begin{lemma}\label{lem:cosines}
Let $p,q,t$ be unit vectors.
\begin{enumerate}
\item If $\dotp pq$ is a rational number with an odd denominator, then $n+x+y$ is even for all
integers $n,x,y$ with $nt+xp+yq=0$.
\item This hypothesis holds if $mq=ap+br$, where $r$ is a unit vector, $m$ and $a$ are odd
integers and $b$ is an even integer.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\dotp pq=g/M$ with $g,M$ integers and $M$ odd. Since $nt=-(xp+yq)$ has length $|n|$,
\[
M(n^2-x^2-y^2)=2xyg .
\]
Hence $n^2-x^2-y^2$ is even, and it has the parity of $n+x+y$.

(2) The length of $br=mq-ap$ gives $b^2=m^2+a^2-2am\dotp pq$. As $m^2+a^2-b^2$ is an even number
$2g$, we obtain $\dotp pq=g/(am)$.
\end{proof}

We shall apply the second part to two steps $p,q$ which are congruent modulo $2G$ and to a third
step $r$ of their plane.

\subsection{Classes modulo two and planes}

\begin{lemma}\label{lem:rankthree-classes}
\begin{enumerate}
\item If $T$ is empty, then $S$ has two bits.
\item If $T$ is not empty, the odd steps have at most four classes. Three of them
form a basis $a,b,c$ of $G/2G$, which can be chosen so that the fourth class, if there
is one, is $a+b+c$ or $a+b$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $F,K,C$ be as in Lemma~\ref{lem:reduction-conics}, and let $\Phi,\Psi$ be the reductions
of $F,K$ modulo $2$. The form $\Phi$ is zero at the class of every step, and $\Phi\ne0$.

(1) There is a class $w$ with $\Phi(w)\ne0$. It is not zero, and no step has class $w$.
Let $\lambda$ and $\mu$ be two linear forms on $G/2G$ whose common zeros are $0$ and
$w$. On each step at least one of them is $1$, so $\lambda$ and a character extending
$\frac12\mu$ are two bits.

(2) If $s=2u$ is an even step, then $C=K(s)=4K(u)$ is even. Hence $\Phi$ and $\Psi$ are
linearly independent, and both are zero at the classes of all steps. Let $a,b,c$ be a basis
chosen among these classes, with coordinates $x,y,z$. Since $\Phi$ and $\Psi$ are zero at
$a,b,c$, they are combinations of $yz,xz,xy$. At the four other nonzero classes
$a+b+c$, $b+c$, $a+c$, $a+b$, the triple $(yz,xz,xy)$ is $(1,1,1)$, $(1,0,0)$,
$(0,1,0)$, $(0,0,1)$ respectively. Two independent linear equations in $\mathbb F_2^3$ have a single
nonzero solution, so at most one of these classes occurs. Rename $a,b,c$ if necessary.
\end{proof}

The next lemma compares lengths modulo $2$ inside a plane. If $p,q$ are two distinct
steps in a plane $P$, they span $P$ over $\Q$, and for every $z\in G\cap P$ there are
integers $n,x,y$, not all even, with $nz=xp+yq$. When $z$ has length one,
\begin{equation}\label{eq:rankthree-length}
n^2=x^2+y^2+2xy\dotp pq .
\end{equation}

\begin{lemma}\label{lem:rankthree-plane}
Let $P$ be a plane.
\begin{enumerate}
\item The classes of three steps in $P$ do not form a basis of $G/2G$.
\item If $P$ contains an even step, it does not contain steps of three classes
$a,b,a+b$, where $a,b$ are independent.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Three steps in $P$ have a relation. Divide it by the common factor of its
coefficients. Its reduction modulo $2$ is then a nontrivial linear relation between the
classes.

(2) Suppose that $t,p,q,s\in P$ have classes $0,a,b,a+b$. Write $nt=xp+yq$ and
$n's=x'p+y'q$ as above. In $G/2G$ the first equality shows that $x,y$ are even, so
$n$ is odd. The second shows that $x',y',n'$ have the same parity, so they
are odd. By \eqref{eq:rankthree-length} for $s$, $2\dotp pq=(n'^2-x'^2-y'^2)/(x'y')$.
Substituting this into \eqref{eq:rankthree-length} for $t$ gives
\[
(n^2-x^2-y^2)\,x'y'=xy\,(n'^2-x'^2-y'^2).
\]
The left-hand side is odd and the right-hand side is even, a contradiction.
\end{proof}

\subsection{Prescribing the angles}

An additive map $G\to\Z/2$ can take any values on three steps whose classes form a
basis. This allows us to set three odd steps aside.

\begin{lemma}\label{lem:rankthree-basis}
Let $p,q,r$ be odd steps whose classes form a basis of $G/2G$. Suppose that a character
$\theta$ sends $T$ into $I_4$ and satisfies $2\theta(s)=\frac12$ for every other odd
step $s$. Then $S$ has a $4$-good character.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:shift}, there is an additive map $f:G\to\Z/2$ such that
$\theta+\frac f2$ sends $p,q,r$ into $I_4$, where $\frac f2$ is extended to a character.
The angles of the even steps do not change. On the other odd steps $\theta$ is $\frac14$ or
$\frac34$, and so is $\theta+\frac f2$.
\end{proof}

Once $p,q,r$ are fixed, the angles of the even steps have to respect their relations
modulo the group generated by the $2s$, where $s$ runs over the other odd steps. If
$|S|\le8$ and $T$ spans $V$ together with these other odd steps, at most two of these relations are
independent. What we need for two relations is known from
work on the lonely runner conjecture.

\begin{lemma}[Malikiosis, Santos and Schymura]\label{lem:rankthree-two}
Let $K$ be a subgroup of $\Z^m$ of rank two. Suppose that $|v|\ge3$ for every nonzero
$v\in K$, and that no element of $K$ has exactly one nonzero coordinate. For every
additive map $\chi:K\to\Q/\Z$ there are $x_1,\dots,x_m\in I_4$ with
$\sum v_jx_j=\chi(v)$ for all $v\in K$.
\end{lemma}

\begin{proof}
Let $v,w$ be a basis of $K$, let $g_j=(v_j,w_j)\in\Z^2$, and let $\mathcal Z\subset\R^2$
be the zonotope $\sum_j[0,g_j]$. The points $\sum_jx_jg_j$ with real
$x_j\in[\frac14,\frac34]$ form a translate of $\frac12\mathcal Z$. It is therefore enough that
the translates of $\frac12\mathcal Z$ by $\Z^2$ cover $\R^2$: each rational point is then
$\sum_jx_jg_j$ modulo $\Z^2$, and the $x_j$ can be taken rational, as solutions of a
linear system with rational coefficients. The width of $\mathcal Z$ in a direction
$(\alpha,\beta)\in\Z^2$ is $\sum_j|\alpha v_j+\beta w_j|$, which is the length of
$\alpha v+\beta w$. Hence $\mathcal Z$ has lattice width at least three, and
\cite[Theorem~D]{MSS} says that $\frac12\mathcal Z$ covers in this way, unless
$\mathcal Z$ is, up to a unimodular map, a certain parallelogram of area $5$. The edges of that
parallelogram are the primitive vectors $(1,0)$ and $(2,5)$
\cite[Lemma~6.2 and Theorem~6.3]{MSS}. In this case only two of the $g_j$ would be
nonzero, and some combination of $v$ and $w$ would have exactly one nonzero coordinate,
which is excluded.
\end{proof}

The Lean theorem \texttt{exists\_values\_of\_two\_relations} gives an independent proof
of this lemma that does not use~\cite{MSS}.

\begin{lemma}\label{lem:rankthree-extension}
Let $P$ be a rational subspace of $V$ of dimension $d\le2$. Let $Z$ be a set of steps
outside $P$ which spans $V$ together with $P$.
\begin{enumerate}
\item If $|Z|\le4-d$, then for every character $\theta_0$ there is a character equal to
$\theta_0$ on $P$ which sends $Z$ into $I_4$.
\item If $|Z|\le5-d$ and $P$ is spanned by a set $R$ of $d$ steps, there is a character
$\theta$ which sends $Z$ into $I_4$ and satisfies $2\theta(s)=\frac12$ for every
$s\in R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The space $V/P$ has dimension $3-d$ and is generated by $Z$, so the relations modulo $P$
between the steps of $Z$ form a group of rank $|Z|-(3-d)\le1$. None of them has exactly one
nonzero coordinate, since the steps of $Z$ are outside $P$. Hence this group is generated by
$0$ or by an element of length at least two, and Lemma~\ref{lem:one-relation} applies.

(2) The steps of $R$ are linearly independent over $\Q$. Fix a character $\theta_0$ with
$\theta_0(s)=\frac14$ for $s\in R$. Let $H$ be the group generated by the vectors $2s$,
$s\in R$, and let $K$ be the group of relations modulo $H$ between the steps of $Z$. They
are relations modulo $P$, so $K$ has rank at most two and none of its elements has exactly
one nonzero coordinate.

If every nonzero element of $K$ has length at least three,
Lemma~\ref{lem:rankthree-two}, or Lemma~\ref{lem:one-relation} if $K$ has rank at most
one, gives values in $I_4$ on $Z$ which respect the relations of $K$ and the values of
$\theta_0$ on $H$. By Lemma~\ref{lem:extension} there is a character $\theta$ with these
values, equal to $\theta_0$ on $H$, and $2\theta(s)=\theta_0(2s)=\frac12$ for $s\in R$.

Otherwise $z+\varepsilon z'=\sum_{s\in R}2\alpha_ss$ with two distinct steps
$z,z'\in Z$, a sign $\varepsilon$ and integers $\alpha_s$. This is a relation between
steps, so Lemma~\ref{lem:reduction-relations} gives
$4|\alpha_s|<2+2\sum_{u\in R}|\alpha_u|$ for every $s\in R$. If $d\le1$, all $\alpha_s$
are zero and $z=-\varepsilon z'$, which is impossible. Hence $R$ has two steps, and their
two coefficients have the same absolute value. The sum of these coefficients is even, and
\[
\theta_0(z+\varepsilon z')=\tfrac12\sum_{s\in R}\alpha_s=0 .
\]
The set $Z\setminus\{z'\}$ still spans $V$ together with $P$. By (1), some character
$\theta$ is equal to $\theta_0$ on $P$ and sends $Z\setminus\{z'\}$ into $I_4$. Then
$\theta(z')=-\varepsilon\theta(z)$ is in $I_4$ too.
\end{proof}

If a plane $P$ contains all the steps except at most two, then $S$ has a $4$-good
character: take for $\theta_0$ a character which is $3$-good for the steps of $P$
(Proposition~\ref{prop:plane}) and apply Lemma~\ref{lem:rankthree-extension}(1). We call
this remark~$(*)$.

We use the second part of the lemma as follows. Choose a set $R$ of at most two odd steps
such that
\begin{itemize}
\item there are exactly three odd steps outside $R$, and their classes form a basis;
\item the space spanned by $R$ contains no even step, and $T\cup R$ spans $V$.
\end{itemize}
If $|S|\le8$, then $|T|+|R|=|S|-3\le5$, and Lemma~\ref{lem:rankthree-extension}(2) with
$Z=T$, followed by Lemma~\ref{lem:rankthree-basis}, gives a $4$-good character. In this case
we say that we \emph{remove} $R$. So $S$ has a $4$-good character as soon as some set $R$ can be
removed. If $R$ has one step $x$, the line $\Q x$ contains no even step,
because two distinct steps are never proportional.

\begin{lemma}\label{lem:rankthree-five}
Suppose that $|T|=3$ and $N=\{x,x',y_1,y_2,y_3\}$, where $\bar x=\bar x'$, and where
$\bar x,\bar y_i,\bar y_j$ is a basis for all $i\ne j$. Then $S$ has a $4$-good
character.
\end{lemma}

\begin{proof}
Consider a set $R$ formed by one of $x,x'$ and one of the $y_i$. The other three odd steps
have independent classes, and we can remove $R$ if the plane it spans contains no step of
$T$. Suppose that this fails for all six choices of $R$. Then the plane
$P$ spanned by $x$ and $y_1$ contains a step of $T$. By
Lemma~\ref{lem:reduction-planes}(3) the steps outside $P$ lie in a second plane $Q$, and
$Q\ne P$ because $S$ has rank three.

Let $u\in P\setminus Q$ and $v\in Q\setminus P$ be two steps. The plane they span contains
no other step: if it contained another step $w\in P$, it would be spanned by $u$ and $w$, so
it would be equal to $P$, and $v$ would be in $P$. The case $w\in Q$ is the same. By our
assumption, $\{u,v\}$ is then none of the six sets $R$.

The line $P\cap Q$ contains at most one step, so one of $x,x'$ is not in it. We may suppose
that it is $x$ and that $x\in P\setminus Q$, since the other cases differ only in the names.
Then no $y_i$ is in $Q\setminus P$, and $P$ contains $x,y_1,y_2$. This contradicts
Lemma~\ref{lem:rankthree-plane}(1).
\end{proof}

\subsection{The proof without an isolated step}

A step is isolated modulo $2$ if some additive map $G\to\Z/2$ is $1$ on this step and $0$
on all the others.

\begin{proposition}\label{prop:rankthree}
Let $S$ have rank three and at most eight steps. If it has eight steps, suppose that none
of them is isolated modulo $2$. Then $S$ has a $4$-good character or two bits.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:rankthree-classes} we may suppose that $T$ is not empty, and we fix the
basis $a,b,c$ given by this lemma.

\medskip\noindent\textbf{First case: the odd steps have classes among $a,b,c,a+b+c$.}
The additive map equal to $1$ on $a$, $b$ and $c$ is $1$ on all odd steps. If $|T|\le2$,
it gives two bits. Suppose now that $|T|\ge3$, so that $3\le|N|\le5$.

\emph{Three odd steps.} If $T$ spans $V$, remove $R=\varnothing$. Otherwise
Proposition~\ref{prop:plane} gives a character which sends $T$ into
$I_3\subset I_4$, and Lemma~\ref{lem:rankthree-basis} applies.

\emph{Four odd steps.} There are at least two odd steps $x$ such that the other three
odd steps have independent classes. Indeed, either two odd steps have the same class, and
each of them can be left out, or the four classes are $a,b,c,a+b+c$, and any three of them
form a basis. If $T\cup\{x\}$ spans $V$ for one of these steps $x$, remove $\{x\}$.
Otherwise $T$ spans a plane containing these two steps $x$. At most two steps are outside
this plane, and $(*)$ applies.

\emph{Five odd steps.} Now $|S|=8$ and no step is isolated. The linear form equal to $1$ on
$a$ and $0$ on $b$ and $c$ is $1$ on $a$ and $a+b+c$ only, and the same holds for $b$ and
$c$. If no step had class $a+b+c$, each of $a,b,c$ would be the class of at least two steps,
which would make six odd steps. Hence all four classes occur, and one of them occurs twice.
Any three of them form a basis, so Lemma~\ref{lem:rankthree-five} applies, with $x,x'$ the
two steps of the same class.

\medskip\noindent\textbf{Second case: $a+b$ is the class of a step.}
Put $d=a+b$. The three classes $a,b,d$ play the same role: their sum is zero, and any two
of them form a basis with $c$. Let $n_u$ be the number of steps of class $u$. We have
$n_a,n_b,n_d,n_c\ge1$. If $|S|=8$, then $n_c\ge2$, because the linear form equal to $1$ on
$c$ and to $0$ on $a$ and $b$ does not isolate a step. In all cases
\begin{equation}\label{eq:rankthree-count}
|T|+n_a+n_b+n_d\le6 ,
\end{equation}
and in particular $|T|\le3$.
For $u\in\{a,b,d\}$ consider the linear form equal to $0$ on $u$, and to $1$ on $c$ and on
the other two classes. It is zero only on $T$ and on the steps of class $u$, so $S$ has two
bits if these steps are linearly independent, in particular if $|T|+n_u\le2$.

\emph{One even step.} By \eqref{eq:rankthree-count} one of $n_a,n_b,n_d$ is $1$, and $S$ has
two bits.

\emph{Three even steps.} Then $n_a=n_b=n_d=1$, and $n_c=|S|-6\le2$. If $n_c=2$,
Lemma~\ref{lem:rankthree-five} applies, with $x,x'$ the two steps of class $c$. If $n_c=1$,
we may remove any step $x$ of class $a$, $b$ or $d$ such that $T\cup\{x\}$ spans $V$. If there
were none, $T$ would span a plane containing steps of classes $a$, $b$ and $d$, contradicting
Lemma~\ref{lem:rankthree-plane}(2).

\emph{Two even steps.} By \eqref{eq:rankthree-count} two of $n_a,n_b,n_d$ are $1$. We name
the classes so that $n_a=n_b=1$, and let $p,q$ be the steps of classes $a,b$. Let $P$ be the
plane spanned by $T$. If $p$ or $q$ is outside $P$, then $S$ has two bits. Suppose now that
$p,q\in P$. By Lemma~\ref{lem:rankthree-plane}(2) and~(1), no step of class $d$ or
$c$ is in $P$. By Lemma~\ref{lem:reduction-planes}(3) all these steps are in a second plane
$Q$. Fix a step $r$ of class $c$. It is in $Q$ and not in $P$, so $Q\ne P$ and at most one
step of $T$ is in $Q$.

Suppose first that no step of $T$ is in $Q$. Let $f:G\to\Z/2$ be an additive map equal to
$1$ on the steps of classes $d$ and $c$, for instance the one with values $1,0,1$ on
$a,b,c$. Extend $\frac f2$ to a character $\eta$, and put $\theta_0(z)=\eta(\frac z2)$. Then
$2\theta_0(s)=\frac12$ for every step $s\in Q$ of class $d$ or $c$.
Lemma~\ref{lem:rankthree-extension}(1), applied to $Q$ and $T$, gives a character equal to
$\theta_0$ on $Q$ which sends $T$ into $I_4$. We conclude by applying
Lemma~\ref{lem:rankthree-basis} with $p,q,r$.

Suppose now that $T=\{t,t'\}$ with $t\in Q$ and $t'\notin Q$. We show that $S$ has two bits,
the first one being the linear form considered above for $u=d$, which is $0$ on $d$ and
$1$ on $a,b,c$. By Lemma~\ref{lem:half} it is
enough that every relation between $t$, $t'$ and the steps of class $d$ has an even sum of
coefficients. The coefficient of $t'$ is zero, because the other steps are in $Q$. If a
single step has class $d$, it is not proportional to $t$ and there is no relation.
Otherwise, by \eqref{eq:rankthree-count}, the class $d$ has two steps $s,s'$. As $s$ and $r$
span $Q$, we can write $ms'=xs+yr$ with integers $m,x,y$ which are not all even. In $G/2G$
this gives $(m-x)d=yc$, so $y$ is even and $m,x$ have the same parity. Hence $m$ and $x$ are
odd, and Lemma~\ref{lem:cosines} shows that every relation between $s$, $s'$ and the unit
vector $t$ has an even sum.
\end{proof}

\subsection{Adding an isolated step}

\begin{lemma}\label{lem:rankthree-isolated}
Let $s\in S$ be isolated modulo $2$. If $S\setminus\{s\}$ has a $4$-good character or two
bits, then $\Gamma(S)$ has a proper $4$-colouring.
\end{lemma}

\begin{proof}
Let $H$ be the group generated by $S\setminus\{s\}$. Some additive map $G\to\Z/2$ is zero on
$H$ and $1$ on $s$, so $ns\in H$ is possible only for even $n$. If $S\setminus\{s\}$ has two bits,
we apply Lemma~\ref{lem:layers}.

Suppose now that $\theta$ is a $4$-good character for $S\setminus\{s\}$. The relations
modulo $H$ of the single vector $s$ are the multiples of an even integer, zero or at least
$2$ in absolute value. By Lemma~\ref{lem:one-relation} the restriction of $\theta$ to $H$
extends to a character which sends $s$ into $I_4$. It is $4$-good for $S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rankthree}]
If $S$ has eight steps and one of them, $s$, is isolated modulo $2$, the other seven have a
$4$-good character or two bits, by Proposition~\ref{prop:rankthree} if their rank is three,
and by Proposition~\ref{prop:plane} if it is smaller. Lemma~\ref{lem:rankthree-isolated}
gives the colouring. In the other cases Proposition~\ref{prop:rankthree} applies to $S$, and
we use Lemma~\ref{lem:bands} or Lemma~\ref{lem:two-bits}.
\end{proof}

\section{At most five relations}\label{sec:five}

The seven unit vectors
\[
1,\quad \omega,\quad \omega^2,\quad \tfrac{1+i\sqrt{15}}4,\quad \tfrac{7+i\sqrt{15}}8,\quad
\tfrac{3+i\sqrt7}4,\quad \tfrac{1+3i\sqrt7}8
\]
have rank four, and each of three planes contains the step $1$ and two others. Is there a unit
vector in the rational span of these vectors, but outside the three planes? It would be equal to
$a+i(b\sqrt3+c\sqrt{15}+d\sqrt7)$ with $a,b,c,d$ rational, and the square of its imaginary part is
$1-a^2$. Hence $6bc\sqrt5+2bd\sqrt{21}+2cd\sqrt{105}$ would be rational. This forces $bc=bd=cd=0$,
because $1,\sqrt5,\sqrt{21},\sqrt{105}$ are linearly independent over $\Q$, and the vector is in one
of the three planes. Lemma~\ref{lem:five-planes} extends this remark to any three planes through a
common step. In this section we prove Theorem~\ref{thm:main-four}, and this lemma is used for the last
configuration.

Proposition~\ref{prop:plane} gives Theorem~\ref{thm:main-four} in rank at most two, and
Theorem~\ref{thm:rankthree} in rank three. We first reduce the other cases to nine directions of
rank four. We then sort these sets by the number $t$ of steps which are divisible by $2$ in $G$. For
$t\ge2$ we set aside four odd steps whose classes form a basis of $G/2G$, as in
Section~\ref{sec:rankthree}. For $t\le1$ we look for two bits, and the argument depends mostly on the
classes of the nine steps in $G/2G$.

We write $[X]$ for the rational span of a set $X$ of vectors, and $\rank X$ for its dimension. A
\emph{solid} is a rational subspace of $\C$ of dimension three. Two distinct steps are never
proportional. We often use this as follows: if $y\in[x,z]$ for three distinct steps, then
$[x,y]=[x,z]=[y,z]$.

\begin{lemma}\label{lem:five-planes}
Let $s,a_1,a_2,a_3$ be steps which are independent over $\Q$, and suppose that each plane
$P_i=[s,a_i]$ contains at least three steps. Then every step in $[s,a_1,a_2,a_3]$ is in
$P_1\cup P_2\cup P_3$.
\end{lemma}

\begin{proof}
After a rotation we may suppose that $s=1$. By Lemma~\ref{lem:reduction-planes}(2) the real part of
$a_i$ is rational. Let $y_i$ be its imaginary part. Then $y_i^2$ is rational, because $|a_i|=1$. The
numbers $y_1,y_2,y_3$ are linearly independent over $\Q$: if $\sum l_iy_i=0$ with $l_i$ rational, then
$\sum l_ia_i$ is a rational number, hence a multiple of $s$, and all $l_i$ are zero.

Let $z=k+\sum l_ia_i$ be a step, with $k,l_1,l_2,l_3$ rational. Its real part is rational and its
length is one, so $(\sum l_iy_i)^2$ is rational. Put $A=l_1l_2$, $B=l_1l_3$ and $C=l_2l_3$. Then
\[
Ay_1y_2+By_1y_3+Cy_2y_3=D\in\Q .
\]
Multiply this equality by $Cy_2-By_1$. The terms in $y_1y_2y_3$ cancel, and
\[
(ACy_2^2+BD)\,y_1-(ABy_1^2+CD)\,y_2+(C^2y_2^2-B^2y_1^2)\,y_3=0 .
\]
The coefficients of $y_1,y_2,y_3$ are rational, so the last one is zero. Hence $Cy_2=\pm By_1$, and
$B=C=0$ by independence. By the same argument with the indices $1$ and $3$ exchanged, $A=B=0$. So at
most one of $l_1,l_2,l_3$ is not zero, and $z$ is in one of the three planes.
\end{proof}

\subsection{Reduction to nine directions of rank four}

If $S$ is the union of two independent families, then $|A|\le2\rank A$ for every $A\subset S$. A
theorem of Edmonds on matroids \cite[Theorem~1]{Ed} says that this necessary condition is
sufficient. Alon, Buci\'c and Sauermann apply it in the same way in the proof of
\cite[Theorem~6.1]{ABS}: for a typical norm on $\R^d$ they divide the unit vectors that occur
into $d$ independent families, and obtain $2^d$ colours. Alon, Buci\'c and Davies
\cite[Lemma~7]{ABD} even obtain a $4$-good character from two independent families. For the
Euclidean norm the condition can fail, since a plane may contain five or more steps, for
example rational points of the unit circle.

\begin{proposition}\label{prop:five-core}
Suppose that Theorem~\ref{thm:main-four} is false, and let $S$ be a counterexample with as few steps
as possible. Then $S$ has nine steps and rank four. Moreover
\begin{enumerate}
\item a plane contains at most four steps, and a solid at most six;
\item no step is isolated modulo $2$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:plane} and Theorem~\ref{thm:rankthree}, the rank $r$ of $S$ is at least four, so
$|S|\le r+5$. We first show that
\begin{equation}\label{eq:five-span}
z\in[S\setminus\{z\}]\qquad\text{for every }z\in S .
\end{equation}
Otherwise $S\setminus\{z\}$ has rank $r-1$ and at most $(r-1)+5$ elements. It is
not a counterexample, so $\Gamma(S\setminus\{z\})$ has a proper colouring $c$ with values in $\Z/4$, and
$y+nz\mapsto c(y)+n$ is a proper colouring of $\Gamma(S)$.

\emph{Solids.} Suppose that a solid $W$ contains at least seven steps. We may suppose that
$W\subset[S]$: otherwise these steps lie in the plane $W\cap[S]$, and we replace $W$ by a solid in $[S]$
that contains this plane. Put $A=S\cap W$ and
$Z=S\setminus A$. The relations of $Z$ modulo $W$ form a group of rank
$|Z|-(r-3)\le8-|A|\le1$. The set $Z$ is not empty, and by~\eqref{eq:five-span} every $z\in Z$ has a
nonzero coefficient in one of these relations. So the rank is one, $|A|=7$, and the relations are the
multiples of a relation without zero coefficient. Moreover $|Z|=r-2\ge2$. Hence every proper subset of
$Z$ is linearly independent modulo $W$. By Proposition~\ref{prop:plane} or
Proposition~\ref{prop:rankthree}, $A$ has a $4$-good character or two bits.

If $A$ has a $4$-good character, its restriction to $W$ extends to a $4$-good character for $S$ by
Lemma~\ref{lem:one-relation}. If $A$ has two bits, then $A=A'\cup B'$, with a character $\alpha$ equal to
$\frac12$ on $A'$ and a character $\beta$ equal to $\frac12$ on $B'$. Let $z_1\in Z$. The sets $\{z_1\}$
and $Z\setminus\{z_1\}$ are independent modulo $W$. By Lemma~\ref{lem:extension} we can change $\alpha$
and $\beta$ outside $W$ so that $\alpha(z_1)=\frac12$ and $\beta=\frac12$ on $Z\setminus\{z_1\}$.
Lemma~\ref{lem:two-bits} then applies to $A'\cup\{z_1\}$ and $B'\cup(Z\setminus\{z_1\})$. In both cases
four colours are enough for $\Gamma(S)$, a contradiction.

\emph{Planes.} Suppose that a plane $P$ contains at least five steps, and put $Z=S\setminus P$. The
relations of $Z$ modulo $P$ form a group $K$ of rank $|Z|-(r-2)\le2$, and none of them has exactly
one nonzero coefficient. If $z\pm z'\in P$ for two distinct steps $z,z'$ of $Z$, the solid $P+\Q z$
contains seven steps, which is excluded. Hence every nonzero element of $K$ has length at least three.
Let $\chi$ be a $3$-good character for $S\cap P$ (Proposition~\ref{prop:plane}). By
Lemma~\ref{lem:one-relation} if $K$ has rank at most one, and by Lemma~\ref{lem:rankthree-two} with
Lemma~\ref{lem:extension} if it has rank two, the restriction of $\chi$ to $P$ extends to a character
which sends $Z$ into $I_4$. It is $4$-good for $S$, a contradiction. This proves (1).

\emph{Nine steps.} The set $S$ is not the union of two independent families, by
Lemmas~\ref{lem:half} and~\ref{lem:two-bits}. By the theorem of Edmonds, some $A\subset S$ satisfies
$|A|\ge2k+1$, where $k=\rank A$. Put $\hat A=S\cap[A]$. The steps outside $\hat A$ raise the rank from
$k$ to $r$, hence $|S\setminus\hat A|\ge r-k$ and $2k+1\le|\hat A|\le k+5$. Thus $k\le4$. The case
$k\le1$ is impossible because two distinct steps are independent, and the cases $k=2$ and $k=3$ are
excluded by~(1). So $k=4$ and $|\hat A|=9$. Now $|S\setminus\hat A|=r-k$, so the steps outside $\hat A$
are independent modulo $[A]$. By~\eqref{eq:five-span} there are none, and $S=\hat A$. As $|A|\ge9$, we also
have $A=S$.

This shows that $|A|\le2\rank A$ for every $A\subset S$ with $A\ne S$. By the theorem of Edmonds, for
each $s\in S$ the set $S\setminus\{s\}$ is the union of two independent families. By
Lemmas~\ref{lem:half} and~\ref{lem:layers}, $s\in\langle S\setminus\{s\}\rangle$. An additive map
$G\to\Z/2$ which is zero on $S\setminus\{s\}$ is then zero on $s$, and $s$ is not isolated.
\end{proof}

From now on $S$ is the set of Proposition~\ref{prop:five-core}. It has no $4$-good character, and it is
not of the form $A\cup B$ of Lemma~\ref{lem:two-bits}. We shall reach a contradiction. As in
Section~\ref{sec:rankthree}, $\bar x$ is the class of $x$ in $G/2G\simeq\mathbb F_2^4$, $T$ is the
set of even steps, $N$ the set of odd steps, and $t=|T|$. The classes of $N$ generate $G/2G$, so
$t\le5$. A \emph{form} is a nonzero linear form on $G/2G$, or the additive map $G\to\Z/2$ it defines.
A relation between vectors of $G$, divided by the common factor of its coefficients, gives a
nontrivial relation between their classes. Hence \emph{steps with independent classes are
linearly independent over $\Q$}.

\subsection{Two criteria}

\begin{lemma}\label{lem:five-form}
For every form $f$, the steps where $f$ is zero are linearly dependent over $\Q$. In particular there
are at least three of them.
\end{lemma}

\begin{proof}
Otherwise $f/2$ extends to a character equal to $\frac12$ where $f=1$, and
Lemma~\ref{lem:half} gives another one equal to $\frac12$ where $f=0$.
\end{proof}

\begin{lemma}\label{lem:five-free}
Let $R$ be a set of $5-t$ odd steps such that the classes of the four other odd steps form a basis of
$G/2G$. Then $[R]$ contains an even step, or $R$ has a relation whose coefficients have an odd sum.
\end{lemma}

\begin{proof}
Suppose that neither is true. By Lemma~\ref{lem:half} a character $\eta$ is equal to
$\frac12$ on $R$, and $\theta_0(z)=\eta(\frac z2)$ defines a character with $2\theta_0=\frac12$ on $R$.
We look for a character $\theta$ with $2\theta=\frac12$ on $R$ which sends $T$ into $I_4$. An
additive map $f:G\to\Z/2$ can take any values on the four other odd steps. By Lemma~\ref{lem:shift} we
can choose it so that $\theta+\frac f2$ sends them into $I_4$. This changes nothing on $T$, and
the values on $R$ remain $\pm\frac14$. So $S$ has a $4$-good character, a contradiction.

It remains to find $\theta$. Let $V'=[T\cup R]$. Its dimension is at least three,
because $|T\cup R|=5$. No even step is in $[R]$, so the relations of $T$ modulo $[R]$ form a group
$K$ of rank $t+\dim[R]-\dim V'$ without element having exactly one nonzero coordinate. If $K$ has rank at most one,
Lemma~\ref{lem:one-relation} with $H=[R]$ extends $\theta_0|_{[R]}$. Otherwise
$t+\dim[R]\ge2+\dim V'\ge5=t+|R|$. Hence $R$ is independent and $\dim V'=3$. Moreover $[R]\ne V'$, since
$T$ is not empty, so $|R|\le2$. Then
Lemma~\ref{lem:rankthree-extension}(2), applied in $V'$ with $P=[R]$ and $Z=T$, gives $\theta$.
\end{proof}

If $t\ge4$, then $R$ has at most one step, neither conclusion is possible, and we have a
contradiction. \emph{Hence $t\le3$.}

\subsection{Three or two even steps}

Let $2\le t\le3$. The relations $\sum_{s\in N}w_s\bar s=0$ with $w_s\in\mathbb F_2$ form a space of
dimension $|N|-4=5-t$. Let $w^1,\dots,w^{5-t}$ be a basis, and attach to each $s\in N$ the vector
$c_s=(w^1_s,\dots,w^{5-t}_s)\in\mathbb F_2^{5-t}$. The relations are the vectors
$(\ell(c_s))_{s\in N}$, where $\ell$ is a linear form on $\mathbb F_2^{5-t}$. In other words, the $c_s$ represent the dual of the
matroid of the classes. This gives the following rules.
\begin{itemize}
\item[(a)] For every $\ell\ne0$, at least two steps have $\ell(c_s)=1$, because odd
steps have nonzero classes. If some steps have dependent classes, there is an $\ell\ne0$ with
$\ell(c_s)=0$ for all the other odd steps $s$.
\item[(b)] The classes of $N\setminus R$ form a basis if and only if the $c_s$, $s\in R$, form
a basis of $\mathbb F_2^{5-t}$. We then call $R$ \emph{free}, and Lemma~\ref{lem:five-free} applies.
\item[(c)] If $D\subset N$ is not empty and $\sum_{s\in D}c_s=0$, some form is $1$ on $D$ and $0$ on
$N\setminus D$. Indeed the indicator vector of $D$ is orthogonal to all the relations, and the vectors
orthogonal to the relations are those formed by the values of a linear form on the classes. By Lemma~\ref{lem:five-form}, $T\cup(N\setminus D)$ is dependent.
\end{itemize}
Every $c_s$ is nonzero, by (c) with $D=\{s\}$ and because $s$ is not isolated.

\begin{proposition}\label{prop:five-three}
In the set $S$ of Proposition~\ref{prop:five-core}, $t\ne3$.
\end{proposition}

\begin{proof}
Suppose $t=3$. The six vectors $c_s$ are in $\mathbb F_2^2\setminus\{0\}$. They divide $N$ into at most
three parts, according to their value. Two steps $s,s'$ in different parts form a free set.
They have no relation, so $[s,s']$ contains an even step.

\emph{Suppose that the same even step is in $[q,p]$ and in $[q,p']$, with $p\ne p'$ outside the part
of $q$.} Then $q,p,p'$ are coplanar, their classes are dependent, and by (a) some $\ell\ne0$ vanishes at
the $c_s$ of the three other odd steps. \emph{These three steps are in the same part.}

By (a), a part has at most four steps. Suppose that a part has four steps
$p_1,\dots,p_4$, and let $q,q'$ be the two others. Two of the planes $[q,p_i]$ contain the same
even step. The three other odd steps are then $q'$ and two of the $p_i$, and they are not in the
same part. Suppose that a part has two steps $q,q'$. There are four steps outside this part, so two of them,
$p$ and $p'$, give planes $[q,p]$ and $[q,p']$ with the same even step. The three other odd steps
contain $q'$, so they are in the part of $q$, which has only two steps. Both cases are impossible. As $6=3+3$
is the only other possibility, there are two parts $\{p_1,p_2,p_3\}$ and $\{q_1,q_2,q_3\}$.

The planes $[p_i,q_1],[p_i,q_2],[p_i,q_3]$ contain different even steps, since $p_j,p_k$ and a step
$q_l$ are never in the same part. The same is true after exchanging the $p_i$ and the $q_i$. Each
even step thus gives a bijection between the two parts, and these three bijections never
agree. With suitable indices modulo $3$, the even steps $T_0,T_1,T_2$ satisfy
$T_j\in[p_i,q_{i+j}]$ for all $i,j$. Let $W=[p_1,p_2,T_0]$. It contains $q_1$ and $q_2$, then $T_1\in[p_1,q_2]$,
then $q_3\in[p_2,T_1]$, and then $p_3\in[q_3,T_0]$. So the odd steps are in a space of dimension three,
but their classes generate $G/2G$. This is a contradiction.
\end{proof}

\begin{proposition}\label{prop:five-two}
In the set $S$ of Proposition~\ref{prop:five-core}, $t\ne2$.
\end{proposition}

\begin{proof}
A free set is a basis for the vectors $c_s$. Its steps may be linearly dependent over $\Q$, and we have to
distinguish the two notions. Suppose $T=\{T_1,T_2\}$ and let $P=[T_1,T_2]$. There are seven vectors $c_s$ in
$\mathbb F_2^3\setminus\{0\}$. Let $\sigma$ be their sum. By (c) and Lemma~\ref{lem:five-form},
\[
\sigma\ne0;\qquad c_s=\sigma\ \Rightarrow\ s\in P;\qquad
c_s+c_{s'}=\sigma\ \Rightarrow\ T_1,T_2,s,s'\text{ are dependent.}
\]
For this take $D=N$, $N\setminus\{s\}$ and $N\setminus\{s,s'\}$.

\smallskip\noindent\emph{No odd step is in $P$.} Suppose that $p\in P$ is odd. If $p,x,y$ is a free
set with $x,y\notin P$, then $P+\Q x=P+\Q y$. Indeed, either $p,x,y$ are dependent, or
$[p,x,y]$ contains some $T_j$, and then it contains $[p,T_j]=P$. Write $\tilde c_s$ for the
image of $c_s$ in $\mathbb F_2^3/\{0,c_p\}\simeq\mathbb F_2^2$. The set $p,x,y$ is free exactly when
$\tilde c_x,\tilde c_y$ are distinct and nonzero. There are at most two odd steps in $P$. If the
nonzero $\tilde c_x$ with $x\notin P$ had at most one value, a nonzero linear form on $\mathbb F_2^2$ vanishing at
this value would be $1$ for at most one odd step, against (a). Hence they have at least two values, and all
the $x\notin P$ with $\tilde c_x\ne0$ are in the same solid containing $P$: two of them with the same value
are compared through a third one with another value. This solid has
at most six steps, so at most $3$ odd steps have $\tilde c_s\ne0$: if $m$ odd steps are in $P$, at most
$4-m$ of them are outside $P$ and at most $m-1$ in $P$, since $\tilde c_p=0$, and $(4-m)+(m-1)=3$. Each of the three nonzero linear forms on $\mathbb F_2^2$ is
$1$ on at least two of these vectors, and each nonzero vector is counted twice in this way. So there are exactly
three of them, and each form vanishes at exactly one. They are the three nonzero vectors
of $\mathbb F_2^2$, and their sum is zero. Hence $\sigma\in\{0,c_p\}$, and
$\sigma=c_p$. The four odd steps with $\tilde c_s=0$ have $c_s=c_p=\sigma$ and are all in $P$, which
then has six steps. This is a contradiction.

\smallskip\noindent\emph{The vectors $c_s$.} Now no $c_s$ is equal to $\sigma$. Group the odd steps
according to the image of $c_s$ in $\mathbb F_2^3/\{0,\sigma\}$. This image is not zero, and there are at most three groups.
The sum of the seven images is zero, so the sizes of the three groups have the same parity: they are
$5,1,1$ or $3,3,1$. We say that a group is \emph{mixed} if $c_s$ takes two values $c,c+\sigma$ in it. All the
steps of a mixed group are then in the same solid containing $P$, so it has at most four steps.

If the sizes are $5,1,1$, the large group has a single value $c$. A nonzero form $\ell$ vanishing
at $c$ and at the vector of one of the two other steps contradicts (a).

If the sizes are $3,3,1$, let $v$ be the step which is alone. Suppose that one group of three has a
single value $c$. Then $c,c_v,\sigma$ form a basis. In the other group the values are $c+c_v$
and $c+c_v+\sigma$. The form equal to $0,0,1$ on $c,c_v,\sigma$ and the form equal to $0,1,1$ show,
by (a), that $c+c_v+\sigma$ occurs at least twice and $c+c_v$ at least once. Therefore
$\sigma=3c+c_v+(c+c_v)+2(c+c_v+\sigma)=0$, a contradiction. So both groups are mixed. We denote them by
$\{x_1,x_2,x_3\}$ and $\{y_1,y_2,y_3\}$, where $x_1$ and $y_1$ carry the values which occur once. With
$a=c_{x_1}$ and $b=c_{y_1}$, the sum of the seven vectors gives
\begin{equation}\label{eq:five-two}
\begin{array}{c|ccccccc}
s&x_1&x_2&x_3&y_1&y_2&y_3&v\\\hline
c_s&a&a+\sigma&a+\sigma&b&b+\sigma&b+\sigma&a+b+\sigma
\end{array}
\end{equation}
where $a,b,\sigma$ is a basis of $\mathbb F_2^3$.

\smallskip\noindent\emph{The last configuration.} Let $X=P+\Q x_1$ and $Y=P+\Q y_1$. They contain the
$x_i$ and the $y_i$ respectively, and $X\ne Y$ because a solid does not contain eight steps.
Hence $X\cap Y=P$.
By (a) and~\eqref{eq:five-two}, the classes of each of the following triples are independent,
since the $c_s$ of the four other steps generate $\mathbb F_2^3$ (for the first triple, they are $b$,
$b+\sigma$ twice, and $a+b+\sigma$):
\[
\{x_1,x_2,x_3\},\qquad\{y_1,y_2,y_3\},\qquad\{x_1,x_2,v\},\qquad\{y_1,x_2,v\}.
\]
The set $\{x_1,x_2,y_1\}$ is free and independent over $\Q$, since $y_1\notin X$. So $[x_1,x_2,y_1]$ contains an even
step, and this step is in $X\cap[x_1,x_2,y_1]=[x_1,x_2]$. Similarly $[x_1,x_3]$ contains an even step, and it is not the same one,
because $x_1,x_2,x_3$ are not coplanar. We number $T_1,T_2$, then $y_2,y_3$, so that
\[
T_1\in[x_1,x_2],\quad T_2\in[x_1,x_3],\quad T_1\in[y_1,y_2],\quad T_2\in[y_1,y_3].
\]
The set $\{x_1,y_1,v\}$ is free. Either it is dependent, or its span contains some $T_j$. As $y_1\notin X$, the
steps $x_1,y_1,T_j$ are independent, so in both cases $v\in[x_1,y_1,T_j]$ for some $j$. Exchanging the indices $1,2$ of $T$ and the indices $2,3$ of $x$ and
$y$ if necessary, we suppose that $v$ is in $\Omega=[x_1,y_1,T_1]$. This solid contains $x_2$ and $y_2$. It does not
contain $T_2$, since otherwise $X=\Omega=Y$. So it does not contain $y_3$.

The set $\{x_2,y_3,v\}$ is free, and it is independent over $\Q$ because $x_2,v\in\Omega$ and
$y_3\notin\Omega$. So $[x_2,y_3,v]$, which meets $\Omega$ in the plane $[x_2,v]$, contains $T_1$ or
$T_2$. If it contains $T_1$, then $T_1\in[x_2,v]$ and $v\in[x_2,T_1]=[x_1,x_2]$. If it
contains $T_2$, it also contains $y_1\in[y_3,T_2]$, and $y_1\in[x_2,v]$. So $x_1,x_2,v$ or
$y_1,x_2,v$ are coplanar. This contradicts the independence of their classes.
\end{proof}

\subsection{At most one even step: nine vectors modulo two}

Let $t\le1$. If there is an even step $T_0$, write $T_0=2^ke$ with $e\in G$ and $\bar e\ne0$. We define the
\emph{reduced class} $\hat s$ of a step $s$ by $\hat s=\bar s$ if $s$ is odd and $\hat T_0=\bar e$. The
nine reduced classes form a family $E$ of nonzero vectors, with possible repetitions. It generates
$\mathbb F_2^4$. As $e$ and $T_0$ are proportional, steps with independent reduced classes are
still independent over $\Q$.

\begin{lemma}\label{lem:five-nine}
Let $E$ be a family of nine nonzero vectors which generates $\mathbb F_2^4$. A vector that occurs twice
in a family makes it dependent.
\begin{enumerate}
\item Either $E$ contains the seven nonzero vectors of a hyperplane, or two forms have no common zero
in $E$.
\item Suppose that for every form $f$ the elements of $E$ where $f$ is zero are linearly dependent. Then $E$
contains the seven nonzero vectors of a hyperplane, or it contains at least twice each of the three nonzero
vectors of a two-dimensional subspace.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $D$ be the set of nonzero vectors which are not in $E$. It has at least six elements. If it
contains three vectors $a,b,a+b$, take two forms whose common zeros are $0,a,b,a+b$. Suppose that it contains
no such triple. Then $D$ is not contained in a hyperplane $H$: for $a\in D$, the six
other nonzero vectors of $H$ would form three pairs $\{x,x+a\}$ with at most one
element in $D$ each. So $D$ contains a basis $a,b,c,d$. It does not contain the sums of two of
these vectors. If it contained $a+b+c+d$, it would not contain the sums of three of them and would
have five elements. Hence every element of $D$ is the sum of one or three vectors of the basis. The
form equal to $1$ on $a,b,c,d$ is $1$ on $D$, and the nonzero elements of its kernel are in $E$.

(2) Suppose that $E$ does not contain the nonzero vectors of a hyperplane. By (1) some
two-dimensional subspace $\Pi$ contains no element of $E$. The other vectors form three cosets
$K_1,K_2,K_3$ of $\Pi$, and each $\Pi\cup K_i$ is the set of zeros of a form. Distinct elements of $K_i$
are dependent only if all four of them are present. By hypothesis, $E$ thus contains $K_i$, or an
element of $K_i$ twice. As $|E|=9$, it contains at most one of the $K_i$. So we may
suppose that $v_2\in K_2$ and $v_3\in K_3$ occur twice. The vector $v_2+v_3$ is in $K_1$. We suppose
that it does not occur twice, and look for a contradiction or another subspace.

\emph{Suppose that $K_1\subset E$.} The only other element $u$ of $E$ is not $v_2+v_3$. There are
three forms $f$ with $f(v_2)=f(v_3)=1$ which are not zero on $\Pi$. The zeros of such a form in $E$
are $v_2+v_3$, $v_2+v_3+p$, where $p\in\Pi$ is not zero, and $u$ if $f(u)=0$. If $u\in K_1$, choose $f$
with $f(u+v_2+v_3)=1$. The zeros are two distinct vectors. If $u\notin K_1$, then $u$ is not a
combination of the two others. In both cases the zeros are independent, a contradiction.

\emph{Suppose that some $v_1\in K_1$ occurs twice.} Let $\delta=v_1+v_2+v_3$. It is a nonzero element
of $\Pi$, and $v_1,v_2,v_3$ are independent. Let $f,f'$ be the two forms equal to $1$ on
$v_1,v_2,v_3$. They are $1$ on $\delta$, and the zeros of $f+f'$ form the hyperplane $[v_1,v_2,v_3]$.
Let $u_1,u_2,u_3$ be the other elements of $E$. The zeros of $f$ in $E$ are among
them and are dependent, and the same is true for $f'$. If the $u_i$ are distinct, this is
possible only if all three are zeros of both $f$ and $f'$. Then $E$ is contained in the hyperplane
$[v_1,v_2,v_3]$, a contradiction. Suppose now that $u_1=u_2$. If $f(u_1)$ or $f'(u_1)$ were $1$, one of the forms would
have at most one zero in $E$. So $f(u_1)=f'(u_1)=0$. Let $K_i$ be the coset of $u_1$. Then $f$ and $f'$
are both $1$ on $u_1+v_i\in\Pi$. This element is a zero of $f+f'$ in $\Pi$, hence it is $\delta$: the form
$f+f'$ is not zero on $\Pi$, since $\Pi$, $v_1$ and $v_2$ generate $\mathbb F_2^4$. So $u_1=v_i+\delta$ is the sum of the two other $v_j$, and these three vectors occur twice.
\end{proof}

\begin{proposition}\label{prop:five-one}
The family $E$ contains the seven nonzero vectors of a hyperplane.
\end{proposition}

\begin{proof}
If $t=0$, two forms without common zero in $E$ are two bits for $S$, and we apply
Lemma~\ref{lem:five-nine}(1). Let $t=1$. We check the hypothesis of Lemma~\ref{lem:five-nine}(2).
Let $f$ be a form. By Lemma~\ref{lem:five-form} there is a relation
$ne+\sum n_ss=0$ between $e$ and the odd steps where $f$ is zero, and we may suppose
that its coefficients are not all even. Modulo $2$ it gives a nontrivial relation between
their classes. If $f(e)=1$, applying $f$ shows that $n$ is even. In all cases the elements of $E$ where $f$
is zero are dependent.

Suppose that $E$ contains at least twice each of the nonzero vectors $v_1,v_2,v_3$ of a two-dimensional
subspace $\Pi'$, and let $u_1,u_2,u_3$ be the three other elements. Consider the three forms which vanish on $\Pi'$. Each of them
is $1$ on at least two odd steps, because the classes of $N$ generate $G/2G$ and no step is isolated. A
vector outside $\Pi'$ is counted for two of these forms. So $u_1,u_2,u_3$ are classes of odd steps
$s_1,s_2,s_3$, they are not in $\Pi'$, and each of the three forms vanishes at exactly one of them. Hence their images modulo
$\Pi'$ are distinct, and $w=u_1+u_2+u_3$ is in $\Pi'$. Therefore $\hat T_0\in\Pi'$. Say $\hat T_0=v_1$, and let $s$
be the odd step with $\bar s=v_1$. We consider the forms $f$ with $f(v_1)=0$ and $f(v_2)=f(v_3)=1$. Their values at
$u_1,u_2,u_3$ are arbitrary, with the only condition that their sum is $f(w)$. If $f(w)=1$, one of these forms is
zero only on the two steps $T_0$ and $s$, against Lemma~\ref{lem:five-form}. If $f(w)=0$, for each $i$ one of them is zero
exactly on $T_0,s,s_i$, and $s_i\in[T_0,s]$. This plane then contains five steps, a contradiction.
\end{proof}

Let $H$ be the hyperplane of Proposition~\ref{prop:five-one}. At least two odd steps $x,y$ have their class
outside $H$, because the classes of $N$ generate $G/2G$ and no step is isolated. Hence $E$ consists of $\hat x,\hat y$ and
of the seven nonzero vectors of $H$, once each. For $w\in H\setminus\{0\}$ let $s_w$ be the step with reduced class $w$.
If $t=1$, the even step is one of the $s_w$. Put $v=\bar x+\bar y\in H$.

We call a two-dimensional subspace $L$ of $H$ a \emph{line}, and write $S_L$ for the three steps
$s_w$ with $w\in L\setminus\{0\}$. Two forms are zero on $L$ and not on the whole of $H$.
They take different values at $x$, and also at $y$. If $v\in L$, one of them is $1$ at $x$ and at $y$. If
$v\notin L$, one of them is zero at $x$ and $1$ at $y$, and the other one is zero at $y$ and $1$ at $x$.
Lemma~\ref{lem:five-form} gives:
\begin{itemize}
\item[(d)] if $v\in L$, then $S_L\cup T$ is dependent;
\item[(e)] if $v\notin L$, then $S_L\cup T\cup\{x\}$ and $S_L\cup T\cup\{y\}$ are dependent.
\end{itemize}
Let $u\in H\setminus\{0\}$ with $s_u=T_0$ if $t=1$. If $t=0$ we take any $u\ne v$. In both cases we may
replace $T$ by $\{s_u\}$ in (d) and (e), and remove it if $u\in L$. In particular
$S_L$ is coplanar if $u,v\in L$. To obtain a contradiction, it is enough to
find a solid containing the seven steps $s_w$.

\smallskip\noindent\emph{First case: $v=0$.} By (d) every line $L\ni u$ gives a coplanar $S_L$. Let
$\{0,a_1,a_2,a_3\}$ be a line which does not contain $u$. By (d) the steps
$s_u,s_{a_1},s_{a_2},s_{a_3}$ are in a solid. It also contains $s_{u+a_i}\in[s_u,s_{a_i}]$, a
contradiction.

\smallskip\noindent\emph{Second case: $v\ne0$ and $u\ne v$.} Let $L,L'$ be the two lines which contain $u$ and
not $v$. Suppose that neither $S_L$ nor $S_{L'}$ is coplanar. By (e) the solids $[S_L]$ and
$[S_{L'}]$ both contain $s_u,x,y$. The reduced classes of these three steps are independent, since $\bar x+\bar y=v\ne u$. So the two
solids are equal. They contain the five steps of $S_L\cup S_{L'}$ and $x,y$, which is excluded.
We may thus suppose that $S_L$ is coplanar, with $L=\{0,u,a,b\}$. Let $W=[s_u,s_v,s_a]$. It contains
$s_b$, and it contains $s_{u+v}$ by (d). By (d) for the line $\{0,v,a,v+a\}$, the steps
$s_u,s_v,s_a,s_{v+a}$ are dependent. As $u,v,a$ are independent, $s_{v+a}\in W$. In the
same way $s_{v+b}\in W$. So $W$ contains the seven $s_w$, a contradiction.

\smallskip\noindent\emph{Third case: $u=v$.} Then $t=1$. Let $\{0,a_1,a_2,a_3\}$ be a line which does not contain $v$. By (d) each
plane $P_i=[T_0,s_{a_i}]$ contains a third step $s_{v+a_i}$. If $T_0,s_{a_1},s_{a_2},s_{a_3}$
were dependent, they would be in a solid, which would contain the seven $s_w$. So they are independent, and
Lemma~\ref{lem:five-planes} shows that $x$ is in some $P_i$. But the reduced classes
$v,a_i,\bar x$ of $T_0,s_{a_i},x$ are independent. This contradiction completes the proof of
Theorem~\ref{thm:main-four}.\qed

\section{The formal proofs and two questions}\label{sec:end}

\subsection{What Lean verifies}\label{sec:lean}
\begingroup\sloppy

The statements of Table~\ref{tab:lean} are proved in Lean~4 with Mathlib, in the package
\texttt{UnitDirections}~\cite{UD}, with no assumption beyond the three standard axioms of
Lean. The formalization works with the whole plane $\C$ and states the rank as the dimension
of the rational span. The formal proofs follow the printed ones, with a few differences. Lean
proves the case of Edmonds' theorem and
the theorem of Malikiosis, Santos and Schymura that we use, in the form of
Lemma~\ref{lem:rankthree-two}, while the text cites them. Some finite statements on
classes modulo $2$, for which the text gives an argument, are checked by
enumeration in Lean. The $33$ colourings of Proposition~\ref{prop:drawing} are evaluated by the kernel
of Lean and are only described here. Every numbered
result of this article has a formal version, except the bound $|S|\le r+2$
in Remark~\ref{rem:spindle}, which is cited. The comparisons with the graphs of~\cite{EI,SF}, the
count of $36$ directions and their rank are not in Lean. The file \texttt{PROOFS.md} of the
package compares each statement with its formal version.\par\endgroup

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Theorem~\ref{thm:main-four} & \texttt{colorable\_four\_of\_card\_le\_max\_five}\\
Corollary~\ref{cor:five} & \texttt{chiMax\_values}, \texttt{card\_ge\_of\_not\_colorable\_four},\\
 & \texttt{finrank\_eq\_three\_of\_card\_eq\_nine}\\
Theorem~\ref{thm:seven} & \texttt{familyDirections\_spec}, \texttt{noTriangle\_iff\_cliqueFree},\\
 & \texttt{not\_congruent\_familyDirections}\\
Proposition~\ref{prop:family-rank} & \texttt{familyDirections\_rank\_spec}\\
Proposition~\ref{prop:drawing} & \texttt{exists\_small\_drawing}\\
Remark~\ref{rem:triangle-rank-three} & \texttt{sevenDirections\_spec}, \texttt{exists\_drawing},\\
 & \texttt{exists\_subgraph\_sevenDirections}\\
Proposition~\ref{prop:plane} & \texttt{hasCharacter\_of\_finrank\_le\_two}\\
Theorem~\ref{thm:rankthree} & \texttt{planeColorable\_four\_of\_finrank\_eq\_three}\\
\bottomrule
\end{tabular}
\caption{Main statements and their Lean declarations, in the namespace
\texttt{UnitDirections}.}
\label{tab:lean}
\end{table}

\subsection{Questions}

\noindent\textbf{Question 1.} Are four colours enough for nine directions of rank three? By
Corollary~\ref{cor:five}, this is the only case left to decide whether $\chimax(9)=4$.

\medskip\noindent\textbf{Question 2.} Does every set of at most eight directions have a
$4$-good character? At most six directions have a $3$-good one \cite{Cr6,Su}. For seven and eight
directions, our proofs sometimes use two bits or a colouring by layers instead of a
character.

\section*{Statement on AI use and verification}
\begingroup\small
Fabien Stepho directed the investigation and coordinated the reviews. AI agents using
GPT-6.3 Astra Max (OpenAI) and Claude Opus 5.6 (Anthropic) developed the results and
proofs, wrote the paper and produced the figures and code. AI agents from both families
reviewed the arguments and ran independent checks. Claude agents also checked the references
and compared the formal statements with the paper. The Lean kernel and con-ron, a second,
independent kernel, checked the same export of the proofs. Section~\ref{sec:lean} says what Lean
verifies and what remains on paper. The author personally reran the Lean verification. No human verification
of the written proofs or of their translation into Lean is claimed.

\endgroup


\begin{thebibliography}{99}
\bibitem{AM}
J.~F.~Alm and J.~Manske, \emph{The vector graph and the chromatic number of the plane,
or how NOT to prove that $\chi(\mathbb E^2)>4$},
Australas. J. Combin. \textbf{66} (2016), 44--49.
\href{https://arxiv.org/abs/1509.01595v2}{arXiv:1509.01595v2}.

\bibitem{ABD}
N.~Alon, M.~Buci\'c and J.~Davies, \emph{Hadwiger--Nelson problem for typical norms},
\href{https://arxiv.org/abs/2609.36220v1}{arXiv:2609.36220v1} (2026).

\bibitem{ABS}
N.~Alon, M.~Buci\'c and L.~Sauermann, \emph{Unit and distinct distances in typical
norms}, Geom. Funct. Anal. \textbf{35} (2025), 1--42.
\href{https://doi.org/10.1007/s00039-025-00698-x}{doi:10.1007/s00039-025-00698-x}.
Numbering of \href{https://arxiv.org/abs/2302.09058v2}{arXiv:2302.09058v2}.

\bibitem{BE}
N.~G.~de~Bruijn and P.~Erd\H os, \emph{A colour problem for infinite graphs and a
problem in the theory of relations}, Indag. Math. \textbf{13} (1951), 371--373.
\href{https://doi.org/10.1016/S1385-7258(51)50053-7}{doi:10.1016/S1385-7258(51)50053-7}.

\bibitem{Coh}
D.~Cohen, \emph{The $\mathbb C$ unit distance graph}, REU paper, University of Chicago, 2007.
\href{https://www.math.uchicago.edu/~may/VIGRE/VIGRE2007/REUPapers/FINALFULL/Cohen.pdf}{Online at
the university}.

\bibitem{Cr5}
Cr-Chromium-24, \emph{Two independent direction relations always admit three colors: five unit
directions suffice for no more than three}, working manuscript, 26~December 2026, file
\texttt{five-unit-directions.md} of the repository
\href{https://github.com/Cr-Chromium-24/astra-math-notes/blob/c25ba72e5091d0f72fbe9cc1c464a469e2259379/five-unit-directions.md}{github.com/Cr-Chromium-24/astra-math-notes}, commit \texttt{c25ba72e50}.

\bibitem{CrF}
Cr-Chromium-24, \emph{A direction-relation flatness criterion for six colors \textup{(}and a
five-color relation-rank-three theorem\textup{)}}, working manuscript, 26~December 2026, file
\texttt{direction-relation-flatness.md} of the repository
\href{https://github.com/Cr-Chromium-24/astra-math-notes/blob/c25ba72e5091d0f72fbe9cc1c464a469e2259379/direction-relation-flatness.md}{github.com/Cr-Chromium-24/astra-math-notes}, commit \texttt{c25ba72e50}.

\bibitem{Cr6}
Cr-Chromium-24, \emph{Six plane unit directions admit three colours: the no-triangle closure},
and the companion note \emph{Six actual unit directions containing an equilateral triple have a
three-band character}, research manuscripts, 29~December 2026, files
\texttt{six-unit-directions-without-triangle.md} and
\texttt{six-unit-directions-containing-triangle.md} of the repository
\href{https://github.com/Cr-Chromium-24/astra-math-notes/blob/8e8dd970fc0cfb1f37e7958a76faad331f6f9707/six-unit-directions-without-triangle.md}{github.com/Cr-Chromium-24/astra-math-notes}, commit \texttt{8e8dd970fc}.

\bibitem{Da}
J.~Davidson, \emph{Coloring monomial Cayley graphs: the one-parameter case},
\href{https://arxiv.org/abs/2610.09474v1}{arXiv:2610.09474v1} (2026).

\bibitem{dG}
A.~D.~N.~J.~de~Grey, \emph{The chromatic number of the plane is at least $5$}, Geombinatorics
\textbf{28} (2018), 18--31.
\href{https://arxiv.org/abs/1804.02385}{arXiv:1804.02385}.

\bibitem{Ed}
J.~Edmonds, \emph{Minimum partition of a matroid into independent subsets}, J. Res.
Nat. Bur. Standards Sect.~B \textbf{69B} (1965), 67--72.
\href{https://doi.org/10.6028/jres.069B.004}{doi:10.6028/jres.069B.004}.

\bibitem{EHKMS}
K.~Eng, T.~Harris, M.~Krebs, M.~Meeks and C.~M.~Schmidt, \emph{Four plane unit vectors
generate a $3$-colorable graph},
\href{https://arxiv.org/abs/2511.10813v1}{arXiv:2511.10813v1} (2025).

\bibitem{EI}
G.~Exoo and D.~Ismailescu, \emph{Small order triangle-free $4$-chromatic unit distance
graphs}, Geombinatorics \textbf{26} (2016), 49--64.

\bibitem{Ga}
S.~Gal\'an, \emph{The Hadwiger--Nelson problem over number fields}, research
repository. Theorem~W is in \texttt{README.md}, the evidence for five and six directions in
\texttt{docs/research-log.md}, both dated 3~October 2026. The reductions at a prime are in
\texttt{notes/local\_colourings.md} and \texttt{notes/quadratic\_planes.md}.
\href{https://github.com/decalion89/chromatic-number-of-the-plane/tree/cb660f322dce47a773f347d39818ffc46e6ca72c}{github.com/decalion89/chromatic-number-of-the-plane}, commit \texttt{cb660f322d}.

\bibitem{He}
M.~J.~H.~Heule, \emph{Trimming graphs using clausal proof optimization},
\href{https://arxiv.org/abs/1907.00929v2}{arXiv:1907.00929v2} (2019). Coordinates in the repository
\href{https://github.com/marijnheule/CNP-SAT/tree/bb414955a6ef5f49f7df2b245b1e778aa67c068a}{github.com/marijnheule/CNP-SAT}, commit \texttt{bb414955a6}.

\bibitem{KS}
M.~Krebs and M.~Sankar, \emph{Abelian groups without $3$-chromatic Cayley graphs},
J. Combin. Theory Ser.~B \textbf{179} (2026), 205--218.
\href{https://doi.org/10.1016/j.jctb.2026.03.004}{doi:10.1016/j.jctb.2026.03.004}.
Numbering of \href{https://arxiv.org/abs/2410.11028v2}{arXiv:2410.11028v2}.

\bibitem{Lu}
M.~Lupini, \emph{Circular colorings of abelian Cayley graphs below four}, preprint,
version~1, 14~September 2026.
\href{https://doi.org/10.5281/zenodo.22758305}{doi:10.5281/zenodo.22758305}.

\bibitem{MSS}
R.~D.~Malikiosis, F.~Santos and M.~Schymura, \emph{Linearly exponential checking is
enough for the lonely runner conjecture and some of its variants}, Forum Math. Sigma
\textbf{13} (2025), e164.
\href{https://doi.org/10.1017/fms.2025.10107}{doi:10.1017/fms.2025.10107}.
Numbering of \href{https://arxiv.org/abs/2411.06903v2}{arXiv:2411.06903v2}.

\bibitem{OAI}
OpenAI, \emph{The chromatic number of the Euclidean plane is seven}, preprint with a Lean
formalization, 9~December 2026, made public on 31~December 2026,
\href{https://github.com/openai/math/tree/a2bbc6fd79ca59f967fa6599169d1e688ca75185}{github.com/openai/math}.

\bibitem{Pa}
J.~Parts, \emph{Graph minimization, focusing on the example of $5$-chromatic unit-distance graphs in
the plane}, Geombinatorics \textbf{29} (2020), 137--166.
\href{https://arxiv.org/abs/2010.12665}{arXiv:2010.12665}.

\bibitem{Pu}
A.~R.~Pullagurla, \emph{Plane colouring with arithmetic constraints:
$\chi(\mathbb Q\times\mathbb Q(\sqrt{11}),1)=4$, hence
$\chi(\mathbb Q\times\mathbb R,1)\ge4$, and exact off-diagonal six-colourings for
$d\in[0.3023,0.3028]\cup[0.3132,0.6671]$}, preprint, version~1, 2~December 2026.
\href{https://doi.org/10.5281/zenodo.24734104}{doi:10.5281/zenodo.24734104}.

\bibitem{SF}
H.~C.~Silva Filho, \emph{Exact certification of the coordinate fields of the
triangle-free Exoo--Ismailescu unit-distance graphs $\mathrm{EI}_{17}$ and
$\mathrm{EI}_{19}$ \textup{(}HoG 51375, 51376\textup{)}: a solvable--non-solvable dichotomy
\textup{(}origami vs.\ $S_{20}$\textup{)} and the Laman-number conjecture},
\href{https://arxiv.org/abs/2607.19995v3}{arXiv:2607.19995v3} (2026).

\bibitem{Su}
F.~Stepho, \emph{Three colours for six directions}, supplement to this article, distributed with the
Lean package~\cite{UD}, file \texttt{supplement.pdf}.

\bibitem{UD}
F.~Stepho, \emph{UnitDirections}, Lean package, version~1.0.0,
\href{https://github.com/fstepho/unit-directions-lean/tree/v1.0.0}{github.com/fstepho/unit-directions-lean}.

\bibitem{To}
A.~Tolmachev, \emph{Five plane unit vectors generate a three-colorable graph}, OpenCombGeo
preprint, 25~December 2026.
\href{https://github.com/OpenCombGeo/opencombgeo.github.io/blob/a63b9c4edf1a2cd7a5162d0ff44d5047323dc365/preprints/five-unit-directions.pdf}{github.com/OpenCombGeo/opencombgeo.github.io}, commit \texttt{a63b9c4edf},
file \texttt{preprints/five-unit-directions.pdf}.

\bibitem{WX}
J.~Wang and F.~Xue, \emph{The flatness and subspace flatness conjectures},
\href{https://arxiv.org/abs/2612.28987v1}{arXiv:2612.28987v1} (2026).
\end{thebibliography}
\end{document}